\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{soul}
\usepackage[hidelinks]{hyperref}

\setlist[enumerate,1]{label=\textup{(\alph*)},ref=\alph*,leftmargin=2.2em,itemsep=2pt,topsep=3pt}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introthm}{Theorem}

\newtheorem{introcor}[introthm]{Corollary}
\newtheorem*{introconj}{Conjecture}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem*{metaconj}{Meta-conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\E}[1]{E_{#1}}
\newcommand{\eu}{\mathrm{e}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\mm}{\mathrm{m}}

\newcommand{\cas}{\mathscr{M}}
\newcommand{\mob}{\boldsymbol{\mu}}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\house}{house}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\Haar}{Haar}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Nm}{N}

\makeatletter
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth 
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@ifempty{#4}{%
      \@tempdima\csname r@tocindent\number#1\endcsname\relax
    }{%
      \@tempdima#4\relax
    }%
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \leaders\hbox{$\m@th\mkern2mu\hbox{.}\mkern2mu$}\hfill
    \nobreak\hbox to\@pnumwidth{\hss\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\makeatother

\begin{document}

\title{Cyclotomic integers in sets of capacity one}
\author{Jacob Monzel}
\address{Department of Mathematics, University of Pennsylvania, Philadelphia, PA 19104, USA}
\email{monzel@sas.upenn.edu}

\subjclass[2020]{Primary 11R06; Secondary 11R18, 31A15, 11C08, 37P05}
\keywords{Robinson's problem, conjugate algebraic integers, cyclotomic integers, logarithmic capacity, equilibrium measure, small-span polynomials, Mahler measure, Kronecker's theorem}

\begin{abstract}
Robinson asked for which real $a$ the interval $[a-2,a+2]$ contains infinitely many complete sets of conjugate algebraic integers. For $a\notin\mathbb{Z}$, the problem is open. We prove that a compact set $E\subset\mathbb{C}$ of logarithmic capacity one contains infinitely many Galois orbits of cyclotomic integers if and only if the support of its equilibrium measure is $b+\mathbb{T}$, $b+[-2,2]$ or $b+i[-2,2]$ for some $b\in\mathbb{Z}$, where $\mathbb{T}$ is the unit circle. The proof also shows that the support of any limit distribution of such orbits has capacity at least one, with equality only for these three sets. Consequently, for $a\notin\mathbb{Z}$ the interval $[a-2,a+2]$ contains only finitely many orbits of cyclotomic integers, uniformly for $a$ in compact subsets of $\mathbb{R}\setminus\mathbb{Z}$, and there are only finitely many equivalence classes of non-cosine small-span polynomials whose roots are cyclotomic integers, which settles Problem 16.5 of McKee and Smyth for such polynomials. We conjecture that $x^2-x-3$ is the only such class. For a compact $E\subset\mathbb{R}$ of capacity one containing infinitely many orbits of bounded degree over $\mathbb{Q}^{\mathrm{ab}}$, we show that the support of its equilibrium measure is $H^{-1}([-2,2])$ for a monic $H\in\mathbb{Q}[x]$, with $H\in\mathbb{Z}[x]$ when $\deg H\le5$. Finally, we formulate conjectures for all orbits in finite unions of intervals, in semialgebraic sets and in preimages of filled Julia sets.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}\label{s1:intro}

We work inside of the complex plane $\C$. An \textit{orbit} is the set of Galois conjugates of an algebraic integer, i.e. an orbit corresponds to an irreducible monic polynomial over $\Z$. We say a subset of $\C$ contains an orbit if it contains all of its elements. For $a\in\R$, we will set $\E a=[a-2,a+2]$.

A natural question is to ask how many orbits a subset of $\C$ contains. The following are classical: restricting to the real line, an interval of length  less than $4$ contains only finitely many orbits (P\'olya, see \cite[Satz~VI**]{Schur1918}; Fekete \cite{Fekete1923}), and an interval of length greater than $4$ contains infinitely many (Robinson \cite{Robinson1962,RobinsonMathZ1964}). These results raise the question: what happens for intervals of \textit{exactly} length $4$? If $a\in\Z$, then $\E a$ contains infinitely many orbits, namely the orbits of $a+2\cos(2\pi/q)$, $q\ge1$, and by a theorem of Kronecker \cite{Kronecker1857} these are all of them (Theorem~\ref{t2:kron}). For the remaining intervals of length $4$ the question is open. Robinson wrote that ``the problem remains open for the critical intervals, except when the end points are rational integers'' \cite[p.~411]{Robinson1964units}, the critical intervals being those of length $4$ (see also \cite[p.~305]{Robinson1962} and, for sets of transfinite diameter one, \cite[p.~415]{RobinsonMathZ1964}).

\begin{question}[Robinson]\label{q1:robinson}
For which $a\in\R$ does $\E a$ contain infinitely many orbits?
\end{question}

The question is restated as open by Greaves \cite[\S1]{Greaves2015}, by Serre \cite[p.~390]{Serre2019}, and by McKee and Smyth as Problems~16.1--16.3 of \cite[p.~278]{McKeeSmyth2021}: is there an interval of length $4$ without integer endpoints that contains infinitely many orbits (16.1), or only finitely many (16.2), and which intervals of length $4$ have which property (16.3)? In terms of logarithmic capacity (a measure of size equal to the transfinite diameter, \S\ref{s2:cap}), $\operatorname{cap}(\E a)=1$. A compact set of capacity less than $1$ contains only finitely many orbits (Fekete \cite{Fekete1923}). A real finite union of intervals of capacity  greater than $1$ contains infinitely many (Robinson \cite{RobinsonMathZ1964}). For sets in $\C$ symmetric about $\R$ the analogous statement holds for neighborhoods of sets of capacity $\ge1$ (Fekete and Szeg\H{o} \cite[Thm.~K, p.~171]{FeketeSzego1955}). Thus, capacity one is the borderline case, which Smith's description of limit distributions in sets of capacity greater than $1$ \cite{Smith2024}, and its extension to sets in $\C$ symmetric about $\R$ by Orloski and Sardari \cite{OrloskiSardari2023}, also leave open. In sum, many people have thought about a version of this question over the years, and the elusive edge case of capacity equals $1$ has remained recalcitrant. 

\subsection{Our main theorem}
By a \emph{cyclotomic integer}, we mean an algebraic integer $\alpha$ such that $\Q(\alpha)/\Q$ is abelian. By the great Kronecker--Weber theorem \cite[Thm.~14.1]{Washington1997} these are exactly the elements of the rings $\Z[\zeta_n]$, $n\ge1$ \cite[Thm.~2.6]{Washington1997}. The conjugates of a cyclotomic integer are cyclotomic integers, and we thus speak of \emph{orbits of cyclotomic integers}. Notice that the infinite families in $\E a$, $a\in\Z$, are of this kind, since $a+2\cos(2\pi/q)=a+\zeta+\zeta^{-1}\in\Z[\zeta]$ with $\zeta=e^{2\pi i/q}$. For a compact set $E\subset\C$ of positive capacity, let $\mu_E$ be its equilibrium measure, the unique probability measure on $E$ of maximal logarithmic energy (\S\ref{s2:cap}). For $[a-2,a+2]$, it is the arcsine law, with density $1/(\pi\sqrt{4-(x-a)^2})$, and for a circle it is normalized arc length. Let $\T=\{z\in\C:|z|=1\}$ be the unit circle in $\C$.  Our main result is the following classification:

\begin{introthm}[Theorem~\ref{t3:main}]\label{t1:main}
Let $E\subset\C$ be compact with $\operatorname{cap}(E)=1$. Then $E$ contains infinitely many orbits of cyclotomic integers if and only if $\operatorname{supp}\mu_E$ is $b+\T$, $b+[-2,2]$ or $b+i[-2,2]$ for some $b\in\Z$.
\end{introthm}
\noindent These three sets contain infinitely many orbits, those of $b+\zeta$, $b+\zeta+\zeta^{-1}$ and $b+i(\zeta+\zeta^{-1})$, $\zeta$ a root of unity, and every orbit contained in one of them is of this form (\S\ref{s3:thmA}).

Theorem~\ref{t1:main} is truly a classification result: among all compact sets of capacity one in $\C$, with no assumption on their shape, it determines those that contain infinitely many orbits of cyclotomic integers. For sets of a special shape, the conclusion is already known or has a quick proof: for real intervals it also follows from work of Calegari, Morrison and Snyder \cite{CMS2011} (Remark~\ref{r4:cms}), for circles and discs from classical results (\S\ref{s1:prior} and Remark~\ref{r4:shapes}), and for vertical segments by reduction to real intervals (Remark~\ref{r4:shapes}). Thus, the true content of Theorem~\ref{t1:main} is the classification for \textit{arbitrary} compact sets of capacity one, together with its limit form. For instance, one can apply it to sets from dynamics: it recovers, for monic $f\in\Z[x]$, the theorem of Dvornicich and Zannier on preperiodic points in $\Q^{\mathrm{ab}}$ via filled Julia sets (the sets of points with bounded forward orbit), and the finiteness of postcritically finite parameters $c\in\Q^{\mathrm{ab}}$ of $z^d+c$ (those for which the orbit of the critical point $0$ is finite) via the sets $M_d$ of parameters for which that orbit is bounded (Corollaries~\ref{c4:preper} and~\ref{c4:pcf}).

Beyond this, we prove a stronger, limit form of Theorem~\ref{t1:main}, in which the set is allowed to change from \textit{orbit to orbit} (Theorem~\ref{t3:limit}). Roughly, it says that if infinitely many orbits of cyclotomic integers, all in some fixed disc, are distributed in the limit like a measure $\rho$, then the support of $\rho$ has capacity at least one, with equality only for the three sets of Theorem~\ref{t1:main}. In particular, it gives finiteness for orbits of cyclotomic integers uniformly for $a$ in compact subsets of $\R\setminus\Z$ (Theorem~\ref{t4:unif}), which we need for small-span polynomials below.

For real sets, Theorem~\ref{t1:main} specializes as follows: 

\begin{introcor}[Corollary~\ref{c4:real}]\label{c1:real}
Let $E\subset\R$ be compact with $\operatorname{cap}(E)=1$. Then $E$ contains infinitely many orbits of cyclotomic integers if and only if $E\supseteq[b-2,b+2]$ for some $b\in\Z$. In that case, $\operatorname{supp}\mu_E=[b-2,b+2]$.
\end{introcor}

Hence, the case $E=\E a$ answers Question~\ref{q1:robinson} for orbits of cyclotomic integers.

\begin{introthm}[Theorem~\ref{t4:A}]\label{t1:A}
Let $a\in\R\setminus\Z$. Then $\E a$ contains only finitely many orbits of cyclotomic integers. Equivalently, only finitely many cyclotomic integers have all their conjugates in $\E a$.
\end{introthm}

So the answer to Problem~16.1 is negative for orbits of cyclotomic integers, and Question~\ref{q1:robinson} for a given $a\notin\Z$ concerns only orbits that are not orbits of cyclotomic integers, i.e. one must look at irreducible monic polynomials over $\Z$ with nonabelian Galois groups. Theorem~\ref{t4:U} extends Theorem~\ref{t1:A}, by a different argument, to orbits of bounded degree over the maximal abelian extension $\Q^{\mathrm{ab}}$ of $\Q$, and Theorem~\ref{t4:unif} makes it uniform for $a$ in compact subsets of $\R\setminus\Z$.

\subsection{Small-span polynomials}
By a \emph{small-span} polynomial, we mean a monic irreducible polynomial $f\in\Z[x]$ of degree $\ge2$ with real roots of span less than $4$ (recall the span is the difference of the largest and smallest roots). We say it is \emph{cosine} if its roots lie in some $[b-2,b+2]$ with $b\in\Z$. Two small-span polynomials $f,g$ of degree $n$ are \emph{equivalent} if $g(x)=f(x+c)$ or $g(x)=(-1)^nf(-x+c)$ for some $c\in\Z$. Capparelli, Del Fra and Sci\`o asked whether there are only finitely many equivalence classes of non-cosine small-span polynomials \cite[\S6, p.~978]{CDS2010}. This is Problem~16.5 of \cite[p.~278]{McKeeSmyth2021}, and a positive answer would imply that $\E a$ contains only finitely many orbits for every $a\notin\Z$ (Proposition~\ref{p4:S}).

\begin{introthm}[Theorem~\ref{t4:cyc}]\label{t1:cyc}
There are only finitely many equivalence classes of non-cosine small-span polynomials whose roots are cyclotomic integers.
\end{introthm}

This settles Problem~16.5 for polynomials whose roots are cyclotomic integers (Corollary~\ref{c4:ms}).\footnote{McKee and Smyth use the word ``cyclotomic'' for small-span polynomials in a different sense (\S\ref{s2:span}).} The proof splits into two cases. After a change of variables $x\mapsto\pm x+c$ with $c\in\Z$, the roots of a non-cosine small-span polynomial lie in $\E\delta$ for some $\delta\in(0,1/2)$. If $\delta<10/33$, its roots have absolute value less than $2+10/33=76/33$, and a theorem of Calegari, Morrison and Snyder on real cyclotomic integers of house (the largest absolute value of a conjugate) less than $76/33$ \cite[Thm.~1.0.5]{CMS2011} leaves only the class of $x^2-x-3$. If $\delta\ge10/33$, we need finiteness for orbits in $\E a$ uniformly in $a\in[10/33,1/2]$, which comes from the limit form above. Proposition~\ref{p4:mom} gives a second proof of this.

A computation in PARI/GP shows that among the $158$ known non-cosine classes \cite[Appendix~A]{CDV2022}, only that of $x^2-x-3$ has roots that are cyclotomic integers (equivalently, abelian Galois group). This leads us to conjecture:

\begin{introconj}[Conjecture~\ref{conj4:x2x3}]
Up to equivalence, $x^2-x-3$ is the only non-cosine small-span polynomial whose roots are cyclotomic integers.
\end{introconj}

Any other such class has span greater than $119/33>\sqrt{13}=\spn(x^2-x-3)$ (Corollary~\ref{c4:119}). The author believes he has a proof of the conjecture for prime conductor, that is, when the roots lie in $\Q(\zeta_p)$ for a prime $p$. It (hopefully) will appear elsewhere, but time will tell. 

\subsection{Beyond cyclotomic integers}
Theorem~\ref{t5:N} gives continuum many compact sets $E\subset\R$ with $\operatorname{cap}(E)=1$ and $E=\operatorname{supp}\mu_E$ that contain infinitely many orbits. This means a description of the sets of capacity one with infinitely many orbits requires some tameness hypothesis. For finite unions of intervals, semialgebraic sets, and preimages of filled Julia sets, we conjecture that infinitely many orbits occur only for sets defined by integral polynomials (Conjectures~\ref{conj5:A}, \ref{conj5:AC} and~\ref{conj5:P}). For orbits of cyclotomic integers, Theorem~\ref{t1:main} proves Conjecture~\ref{conj5:AC} and the forward directions of Conjectures~\ref{conj5:A} and~\ref{conj5:P}. They are instances of a meta-conjecture (\S\ref{s5:special}): infinitely many orbits in a tame set of capacity one arise only from torsion or from preperiodic points.

For real sets, Corollary~\ref{c1:real} partially extends to orbits of bounded degree over $\Q^{\mathrm{ab}}$, with integer translates of $[-2,2]$ replaced by polynomial preimages. We see this as evidence for Conjecture~\ref{conj5:A} beyond the cyclotomic case.

\begin{introthm}[Theorem~\ref{bd:real}]\label{bd:intro}
Let $E\subset\R$ be compact with $\operatorname{cap}(E)=1$, and suppose that $E$ contains infinitely many orbits of algebraic integers $\alpha$ with $[\Q^{\mathrm{ab}}(\alpha):\Q^{\mathrm{ab}}]\le d$. Then there are $e\le d$ and a monic $H\in\Q[x]$ of degree $e$ such that:
\begin{enumerate}
\item $\operatorname{supp}\mu_E=H^{-1}([-2,2])$, a finite union of disjoint nondegenerate compact intervals, and $E\setminus\operatorname{supp}\mu_E$ is polar.
\item $e\int x^j\,d\mu_E\in\Z$ for all $j\ge0$, and it is the $j$-th power sum of the roots of $H$ for $1\le j<2e$. So $k!$ times the coefficient of $x^{e-k}$ in $H$ is an integer, and $H\in\Z_\ell[x]$ for every prime $\ell>e$.
\item The simple roots of $H^2-4$, which are the endpoints of the components of $\operatorname{supp}\mu_E$, are algebraic integers, and the other roots are double.
\item If $H-2$ or $H+2$ has at most one multiple root, or $\operatorname{supp}\mu_E$ is an interval, then $H\in\Z[x]$. This holds if $e\le5$.
\end{enumerate}
\end{introthm}

Conversely, if $H\in\Z[x]$, then $H^{-1}([-2,2])$ does contain infinitely many such orbits: those of the roots of $H(x)=\zeta+\zeta^{-1}$, $\zeta$ a root of unity. So for these orbits, the forward direction of Conjecture~\ref{conj5:A} comes down to showing that $H$ has integer coefficients (Conjecture~\ref{bd:conj}). By (b), only primes $\ell\le e$ can occur in the denominators of $H$, and by (d) none occur when $e\le5$. In particular, this direction holds for orbits of degree at most $5$ over $\Q^{\mathrm{ab}}$ (Corollary~\ref{bd:A2}). The proof combines the energy argument of \S\ref{s3:proofs}, applied to the minimal polynomial over $\Q^{\mathrm{ab}}$, with a classical criterion: a finite union of compact intervals is $H^{-1}([-2,2])$ for some real polynomial $H$ exactly when its equilibrium measure gives each interval rational mass (see Totik \cite[Lemma~2.2]{Totik2001}).

\subsection{Related work and idea of proof}\label{s1:prior}
The study of small cyclotomic integers goes back to Robinson \cite{Robinson1965}. The proof of Theorem~\ref{t1:main} starts from a theorem of Loxton \cite{Loxton1972}, after Cassels \cite{Cassels1969}, which implies that a cyclotomic integer of house at most $B$ is a sum of at most $\ell(B)$ roots of unity (Theorem~\ref{t2:loxton}). Bajpai, Das, Kedlaya and Mello \cite{BDKM2026} combined this with the equidistribution of Galois orbits of torsion points on tori (Bilu \cite{Bilu1997}, Yuan \cite{Yuan2008}) to classify cyclotomic integers of bounded house. Earlier, Bajpai, Das, Kedlaya, Le, Lee, Leudi\`ere and Mello \cite[Thm.~1.2 and Cor.~4.5]{BDKLLLM2025} determined the exceptional set in Cassels's theorem on cyclotomic integers of small house, proving the last open conjecture of \cite{Robinson1965}. What we need of torus equidistribution is elementary: the Fourier formula \eqref{e2:fourier} for Ramanujan sums, used through Lemma~\ref{l2:diag}. The step specific to capacity one is an energy argument: averaging Mahler measures over the Galois group shows that the image of each torus component of the limit distribution is the equilibrium measure of the limit set, and the several-variable Kronecker theorem of Boyd and Smyth (Theorem~\ref{t2:boydsmyth}) then reduces the problem to one variable.

For circles more is known, for all orbits: a circle $|z-a|=1$ with $a\notin\Z$ contains only finitely many orbits, except possibly when $a$ is real algebraic of degree $\ge5$ and not totally real. For non-real $a$ this is elementary: orbits are stable under complex conjugation, so every orbit on the circle lies in its intersection with the conjugate circle, which has at most two points. For real $a$ it follows from work of Ennola \cite[p.~337]{Ennola1973} (transcendental $a$), Robinson \cite[Thm.~1.1, p.~41]{Robinson1969} and Ennola and Smyth \cite[Thm.~4]{EnnolaSmyth1974} (rational $a$, where for $a\notin\Z$ there is no orbit at all), Ennola \cite[Thms.~1 and~3, pp.~342 and~345]{Ennola1973} (totally real irrational $a$, where the interval in Theorem~3 has length $<4$), and Ennola and Smyth \cite[Thms.~1 and~2, pp.~4--6]{EnnolaSmyth1974} (real $a$ of degree $3$ or $4$ that is not totally real, where Theorem~1 requires an irrational squared radius for an orbit with at least three elements). For orbits of cyclotomic integers, Remark~\ref{r4:shapes} covers every $a\notin\Z$.

Loxton's theorem is also the starting point of the theorem of Dvornicich and Zannier on preperiodic points in the cyclotomic closure of a number field \cite{DZ2007}, and of its extension by Ji, Xie and Zhang to regular endomorphisms of $\mathbb{A}^N$ \cite{JXZ2025}. For postcritically finite parameters of $z^d+c$, see Ingram and Mello \cite{IngramMello2026}, Zhang \cite{Zhang2026}, Sano \cite{Sano2026}, who lists those in $\Q^{\mathrm{ab}}$, and Corollary~\ref{c4:pcf}. Finally, Theorem~\ref{t4:U} is a capacity analogue of lower bounds of Amoroso and Zannier for heights over abelian extensions of number fields \cite{AmorosoZannier2000,AmorosoZannier2010}: in both, what matters is the degree relative to an abelian extension, not the degree over $\Q$.

\section{Some preliminaries}\label{s2:prelim}
This section collects the notation and background used throughout: capacity and equilibrium measures, cyclotomic integers and tori, and span.

\subsection{Notation and background material}\label{s2:orbits}
For compact $E\subset\C$, let $\Irr_E$ be the set of orbits contained in $E$, equivalently of monic irreducible $f\in\Z[x]$ with all roots in $E$. Notice that orbits are stable under complex conjugation. For an algebraic integer $\alpha$ of degree $n$, let $\rho_\alpha$ be the Borel probability measure on $\C$ that gives mass $1/n$ to each conjugate of $\alpha$, that is, $\rho_\alpha=n^{-1}\sum_\sigma\delta_{\sigma(\alpha)}$, where the sum is over the $n$ complex embeddings $\sigma$ of $\Q(\alpha)$ and $\delta_z$ is the Dirac measure at $z$. We call $\rho_\alpha$ the \emph{orbit measure} of $\alpha$. We let $\house(\alpha)=\max_\sigma|\sigma(\alpha)|$ be its house, the maximum over the $n$ complex embeddings $\sigma$ of $\Q(\alpha)$.

We write $\eu(x)=\exp(2\pi i x)$ and $\zeta_m=\eu(1/m)$. Recall that $\eu$ identifies $\T$ with $\R/\Z$, and $\T^N$ with $(\R/\Z)^N$. For $q\ge1$ let $\Theta_q=\{2\cos(2\pi k/q):\gcd(k,q)=1\}$, the orbit of $2\cos(2\pi/q)=\zeta_q+\zeta_q^{-1}$, since its conjugates are its images under $\Gal(\Q(\zeta_q)/\Q)$, which consists of the maps $\zeta_q\mapsto\zeta_q^k$ with $\gcd(k,q)=1$. For $n\ge1$ let $D_n\in\Z[y]$ be the $n$-th Dickson polynomial, the monic polynomial of degree $n$ with $D_n(w+w^{-1})=w^n+w^{-n}$, so that $D_n(2\cos\theta)=2\cos n\theta$. It exists by induction, since $D_1=y$, $D_2=y^2-2$ and $D_{n+1}=yD_n-D_{n-1}$, and it is unique since $w+w^{-1}$ takes infinitely many values. Taking $w=1$ gives $D_n(2)=2$, and replacing $w$ by $-w$ gives $D_n(-y)=(-1)^nD_n(y)$. In particular, $D_n$ has no term in $y^{n-1}$.

For an algebraic integer $\alpha$, the degree $[\Q^{\mathrm{ab}}(\alpha):\Q^{\mathrm{ab}}]$ is the same for all conjugates of $\alpha$, since $\Q^{\mathrm{ab}}/\Q$ is Galois. We call this the \emph{degree of the orbit over $\Q^{\mathrm{ab}}$}. The orbits of degree $1$ over $\Q^{\mathrm{ab}}$ are the orbits of cyclotomic integers.

Finally, let $b\in\Z$. The map $\alpha\mapsto\pm\alpha+b$ sends algebraic integers to algebraic integers and orbits to orbits, leaves the field $\Q(\alpha)$ unchanged, and maps $\E a$ onto $\E{\pm a+b}$. Hence, it matches the orbits in $\E a$ with those in $\E{\pm a+b}$, preserving whether they are orbits of cyclotomic integers and their degree over $\Q^{\mathrm{ab}}$. Choosing the sign and $b$ suitably, we may therefore assume $0\le a\le1/2$, that is, $a=\dist(a,\Z)$.

\begin{lemma}\label{l2:theta}
Let $q\ge3$. We have $\max\Theta_q=2\cos(2\pi/q)$, and $\Theta_q$ contains a number less than or equal to $-2\cos(4\pi/q)$. Moreover $-\Theta_q=\Theta_{q'}$ for some $q'$.
\end{lemma}

\begin{proof}
Up to sign and modulo $q$ we may take $0<k\le q/2$, and cosine is decreasing on $[0,\pi]$, so the maximum is attained at $k=1$. For the second claim, let $j=(q-1)/2$, $q/2-1$ or $q/2-2$ according as $q$ is odd, $4\mid q$ or $q\equiv2\bmod4$. Then $\gcd(j,q)$ divides $q-2j\in\{1,2,4\}$ and $j$ is odd in the last two cases, so $\gcd(j,q)=1$. Moreover $2\cos(2\pi j/q)=-2\cos(m\pi/q)\le-2\cos(4\pi/q)$ with $m=1,2,4$ respectively (for $q=3$, $-2\cos(4\pi/3)=1$). Finally, let $\zeta=\zeta_q$. Then $-(\zeta+\zeta^{-1})=(-\zeta)+(-\zeta)^{-1}$, and $-\zeta$ is a primitive $q'$-th root of unity for some $q'$, hence a conjugate of $\zeta_{q'}$. Since $\sigma(-x)=-\sigma(x)$ for every automorphism $\sigma$, $-\Theta_q$ is the orbit of $(-\zeta)+(-\zeta)^{-1}$, which is the orbit of $\zeta_{q'}+\zeta_{q'}^{-1}$, that is, $\Theta_{q'}$.
\end{proof}

\subsection{Capacity and equilibrium measures}\label{s2:cap}
We follow \cite{Ransford1995}. For a Borel probability measure $\nu$ on $\C$ with compact support, the \emph{potential} and the \emph{energy} are defined to be  
\[
p_\nu(z)=\int\log|z-w|\,d\nu(w),\qquad I(\nu)=\iint\log|z-w|\,d\nu(z)\,d\nu(w)\in[-\infty,\infty).
\]
A set $E\subset\C$ is \emph{polar} if $I(\nu)=-\infty$ for every such $\nu\ne0$ with $\operatorname{supp}\nu$ a compact subset of $E$. The \emph{capacity} of $E$ is $\operatorname{cap}(E)=\sup_\nu\exp I(\nu)$ over such $\nu$. This means $\operatorname{cap}(E)=0$ if and only if $E$ is polar. For compact $K$ with $\operatorname{cap}(K)>0$, an \emph{equilibrium measure} of $K$ is a Borel probability measure $\nu$ on $K$ attaining the supremum, that is, with $I(\nu)=\log\operatorname{cap}(K)$: it spreads unit mass on $K$ as evenly as possible \cite[Defs.~3.2.2, 3.3.1, 5.1.1]{Ransford1995}. Let $\Omega_K$ be the unbounded component of $\C\setminus K$, let $\partial_eK=\partial\Omega_K$ be the \emph{exterior boundary} of $K$, and let $\widehat K=\C\setminus\Omega_K$ be the \emph{filled set} of $K$.

\begin{theorem}\label{t2:cap}
Let $K\subset\C$ be compact with $\operatorname{cap}(K)>0$.
\begin{enumerate}
\item\label{t2:cap:unique} $K$ has a unique equilibrium measure $\mu_K$. It satisfies $\operatorname{supp}\mu_K\subset\partial_eK$ and $I(\mu_K)=\log\operatorname{cap}(K)$ \cite[Thms.~3.3.2, 3.7.6]{Ransford1995}. Hence a Borel probability measure $\nu$ on $K$ with $I(\nu)\ge\log\operatorname{cap}(K)$ equals $\mu_K$.
\item\label{t2:cap:mono} If $K'\subset K$ then $\operatorname{cap}(K')\le\operatorname{cap}(K)$. Moreover $\operatorname{cap}(\alpha K+\beta)=|\alpha|\operatorname{cap}(K)$ for $\alpha,\beta\in\C$, and $\operatorname{cap}(K)=\operatorname{cap}(\partial_eK)=\operatorname{cap}(\widehat K)$ \cite[Thm.~5.1.2]{Ransford1995}.
\item\label{t2:cap:frostman} \textup{(Frostman)} $p_{\mu_K}\ge\log\operatorname{cap}(K)$ on $\C$, and $p_{\mu_K}=\log\operatorname{cap}(K)$ on $K\setminus F$ for an $F_\sigma$ polar set $F\subset\partial K$ \cite[Thm.~3.3.4]{Ransford1995}.
\item\label{t2:cap:atoms} A Borel probability measure of finite energy gives measure $0$ to every Borel polar set, and countable sets are polar \cite[Thm.~3.2.3, Cor.~3.2.5]{Ransford1995}. In particular $\mu_K$ has no atoms.
\item\label{t2:cap:green} For $z\in\Omega_K$, $p_{\mu_K}(z)-\log\operatorname{cap}(K)=g_{\Omega_K}(z,\infty)>0$, where $g_{\Omega_K}$ is the Green's function of $\Omega_K$ \cite[Thms.~4.4.2--4.4.3, 5.2.1]{Ransford1995}.
\item\label{t2:cap:disc} For $w\in\C$ and $r>0$, the closed disc $\overline D(w,r)$ and the circle $\partial D(w,r)$ have capacity $r$, and the equilibrium measure of both is normalized arc length on $\partial D(w,r)$ \cite[Cor.~5.2.2, Cor.~3.7.7]{Ransford1995}.
\item\label{t2:cap:interval} $\operatorname{cap}([u,v])=(v-u)/4$ for real $u<v$ \cite[Cor.~5.2.4]{Ransford1995}. If $q\in\C[z]$ has degree $d\ge1$ and leading coefficient $a_d$, then $\operatorname{cap}(q^{-1}(K))=(\operatorname{cap}(K)/|a_d|)^{1/d}$ \cite[Thm.~5.2.5]{Ransford1995}.
\end{enumerate}
\end{theorem}

In (\ref{t2:cap:mono}), $\operatorname{cap}(\widehat K)=\operatorname{cap}(K)$ because $\widehat K$ and $K$ have the same exterior boundary. In (\ref{t2:cap:green}), \cite[Thm.~4.4.2]{Ransford1995} constructs $g_{\Omega_K}(\cdot,\infty)$ as $p_\nu-I(\nu)$ with $\nu$ the equilibrium measure of $\widehat K$, and $\nu=\mu_K$ by uniqueness, as $\mu_K$ is a probability measure on $\widehat K$ with $I(\mu_K)=\log\operatorname{cap}(K)=\log\operatorname{cap}(\widehat K)$ (Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:mono})}). In (\ref{t2:cap:disc}), the case of the circle, which is the exterior boundary of the disc, follows from \cite[Thm.~5.1.2(d)]{Ransford1995} and (\ref{t2:cap:unique}).

\begin{lemma}\label{l2:polar}
Let $E\subset\C$ be compact with $\operatorname{cap}(E)=1$, and let $K\subset E$ be compact with $\mu_E(K)=1$. Then $\operatorname{cap}(K)=1$, $\mu_K=\mu_E$, and $E\setminus\widehat K$ is polar.
\end{lemma}

\begin{proof}
$\mu_E$ is a probability measure on $K$ with $I(\mu_E)=0$, so $\operatorname{cap}(K)\ge1$. Also $\operatorname{cap}(K)\le\operatorname{cap}(E)=1$. By Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:unique})}, $\mu_E=\mu_K$. For $z\in E\setminus\widehat K=E\cap\Omega_K$, Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:green})} gives $p_{\mu_E}(z)=p_{\mu_K}(z)>0$. By Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:frostman})} applied to $E$, $p_{\mu_E}=0$ on $E$ outside a polar set $F$. So $E\setminus\widehat K\subset F$ is polar.
\end{proof}

For a nonzero Laurent polynomial $P\in\C[Y_1^{\pm1},\dots,Y_d^{\pm1}]$, let
\[
\mm(P)=\int_{\T^d}\log|P(\eu(y_1),\dots,\eu(y_d))|\,dy
\]
be its logarithmic Mahler measure. For $d=1$ and $P=cY^k\prod_i(Y-\beta_i)$ with $k\in\Z$, Jensen's formula gives $\mm(P)=\log|c|+\sum_i\log\max(1,|\beta_i|)$. Let $\lambda_a$ be the push-forward of Lebesgue measure on $[0,1]$ under $\theta\mapsto a+2\cos2\pi\theta$ (i.e. the arcsine law) which has density $d\lambda_a(x)=dx/\bigl(\pi\sqrt{4-(x-a)^2}\bigr)$ on $(a-2,a+2)$.

\begin{lemma}\label{l2:arcsine}
We have the following
\begin{enumerate}
\item\label{l2:arcsine:a} $\lambda_a$ has no atoms, $\int x\,d\lambda_a=a$ and $\int(x-a)^2\,d\lambda_a=2$.
\item\label{l2:arcsine:b} $\int\log|x-z|\,d\lambda_a(x)=0$ for every $z\in\E a$.
\item\label{l2:arcsine:c} $\operatorname{cap}(\E a)=1$, and $\lambda_a$ is the equilibrium measure of $\E a$.
\end{enumerate}
\end{lemma}

\begin{proof}
(\ref{l2:arcsine:a}) $\int_0^1 2\cos 2\pi\theta\,d\theta=0$ and $\int_0^1 4\cos^2 2\pi\theta\,d\theta=2$. (\ref{l2:arcsine:b}) With $Y=\eu(\theta)$, $x=a+Y+Y^{-1}$ and $|x-z|=|Y^2-(z-a)Y+1|$, so the integral is $\mm(Y^2-(z-a)Y+1)$. Since $|z-a|\le2$, the roots of $Y^2-(z-a)Y+1$ lie on $|Y|=1$, and Jensen's formula gives $0$. (\ref{l2:arcsine:c}) $\operatorname{cap}(\E a)=1$ by Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:interval})}. Integrating (\ref{l2:arcsine:b}) against $\lambda_a$ gives $I(\lambda_a)=0$, so $\lambda_a=\mu_{\E a}$ by Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:unique})}.
\end{proof}

\begin{theorem}[Serre {\cite[Thm.~1.2.6]{Serre2019}}; after Fekete--Szeg\H{o} \cite{FeketeSzego1955} and Bilu \cite{Bilu1997}]\label{t2:serre}
Let $\alpha_1,\alpha_2,\dots$ be algebraic integers in pairwise distinct orbits, with $\sup_n\house(\alpha_n)<\infty$, and suppose that $\rho_{\alpha_n}\to\rho$ weakly. Then $\operatorname{cap}(\operatorname{supp}\rho)\ge1$, and if $\operatorname{cap}(\operatorname{supp}\rho)=1$, then $\rho=\mu_{\operatorname{supp}\rho}$.
\end{theorem}

This is (1.2.8) of \cite[Thm.~1.2.6]{Serre2019}, applied with $K$ a closed disc containing all conjugates of all $\alpha_n$. The minimal polynomials of the $\alpha_n$ are pairwise distinct elements of $\Irr_K$, so $\Irr_K$ is infinite. In Serre's enumeration $P_1,P_2,\dots$ of $\Irr_K$, for each $m$ at most $m-1$ of the $\rho_{\alpha_n}$ are among $\delta_{P_1},\dots,\delta_{P_{m-1}}$. So $\rho$ lies in the closed set $M_m$ of \cite[\S1.2]{Serre2019} for every $m$, hence in $M_\infty=\bigcap_mM_m$.

\begin{corollary}[Equidistribution; cf.\ {\cite[Thm.~1]{Rumely1999}}, {\cite[Thm.~2.1]{PritskerCrelle2011}}]\label{t2:equi}
Let $E\subset\C$ be compact with $\operatorname{cap}(E)=1$, and let $\alpha_1,\alpha_2,\dots$ be pairwise non-conjugate algebraic integers with all conjugates in $E$. Then $\rho_{\alpha_n}\to\mu_E$ weakly.
\end{corollary}

\begin{proof}
The probability measures on $E$ form a compact metrizable space, so it suffices to show that every subsequential limit $\rho$ equals $\mu_E$. Such a $\rho$ is a probability measure on $E$. By Theorem~\ref{t2:serre}, $1\le\operatorname{cap}(\operatorname{supp}\rho)\le\operatorname{cap}(E)=1$, so $\rho=\mu_{\operatorname{supp}\rho}$ and $I(\rho)=0=\log\operatorname{cap}(E)$. By Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:unique})}, $\rho=\mu_E$.
\end{proof}

\begin{theorem}[Kronecker {\cite{Kronecker1857}}; {\cite[Thms.~1.3 and~1.4]{McKeeSmyth2021}}]\label{t2:kron} We have the following:
\begin{enumerate}
\item\label{t2:kron:a} A nonzero algebraic integer all of whose conjugates lie in $\{|z|\le1\}$ is a root of unity.
\item\label{t2:kron:b} $\Irr_{[-2,2]}$ consists of the orbits $\Theta_q$, $q\ge1$. In particular $\Irr_{\E a}$ is infinite for $a\in\Z$.
\end{enumerate}
\end{theorem}

\subsection{Cyclotomic integers and tori}\label{s2:tori}
By Theorem~\ref{t2:loxton} below, a cyclotomic integer $\beta$ of bounded house is a sum of boundedly many roots of unity, so $\beta=\Sigma(x)$ for a point $x\in\T^N$ of finite order, where $\Sigma(x)=\sum_{j=1}^N\eu(x_j)$. Then $\rho_\beta$ is the push-forward under $\Sigma$ of the uniform measure on the Galois orbit of $x$ (\S\ref{s3:proofs}, Step~1). This subsection collects what we need about these measures on $\T^N$ (Lemma~\ref{l2:diag}) and about Mahler measures of Laurent polynomials (Lemma~\ref{l2:vertex} and Theorem~\ref{t2:boydsmyth}).

\begin{theorem}[{\cite[Thm.~2.1]{BDKM2026}}; a consequence of Loxton {\cite[Thm.~1]{Loxton1972}}]\label{t2:loxton}
For every $B\ge0$ there is $\ell(B)\in\N$ such that every cyclotomic integer $\beta$ with $\house\beta\le B$ is a sum of at most $\ell(B)$ roots of unity.
\end{theorem}

For $q\ge1$ and $r\in\Z$ let $c_q(r)=\sum_{t\in(\Z/q)^\times}\eu(tr/q)$ be the Ramanujan sum. With $g=\gcd(q,r)$, $c_q(r)=\mob(q/g)\varphi(q)/\varphi(q/g)$ \cite[Thm.~272, p.~309]{HardyWright2008}, where $\mob$ is the M\"obius function and $\varphi$ is Euler's function, so
\begin{equation}\label{e2:ram}
\frac{c_q(r)}{\varphi(q)}=\frac{\mob(q')}{\varphi(q')},\qquad q'=q/g=\ord\eu(r/q).
\end{equation}

A \emph{torsion point} of $\T^N$ is a point of $\Q^N/\Z^N$. If $x\in\T^N$ has order $m$, its \emph{Galois orbit} is $\{tx:t\in(\Z/m)^\times\}$. It corresponds under $\eu$ to an orbit of $\Gal(\overline\Q/\Q)$ on $(\overline\Q^*)^N$. Let $\nu_x$ be the uniform probability measure on it. For $h\in\Z^N$, \eqref{e2:ram} gives us
\begin{equation}\label{e2:fourier}
\hat\nu_x(h)=\int\eu(-h\cdot y)\,d\nu_x(y)=\frac{\mob(q)}{\varphi(q)},\qquad q=\ord\eu(h\cdot x).
\end{equation}
A sequence $(x_n)$ of torsion points is \emph{strict} if, for every $h\in\Z^N\setminus\{0\}$, $h\cdot x_n\in\Z$ for only finitely many $n$ \cite[p.~465]{Bilu1997}, \cite[Def.~3.1]{BDKM2026}.

For a strict sequence, $\ord\eu(h\cdot x_n)\to\infty$ for every $h\ne0$, so \eqref{e2:fourier} gives $\nu_{x_n}\to\Haar(\T^N)$ weakly. This is the case of torsion points of Bilu's equidistribution theorem \cite[Thm.~1.1]{Bilu1997}, see also \cite[Cor.~3.8]{BDKM2026}. We do not use that theorem: we use \eqref{e2:fourier} directly, for arbitrary sequences, through the following lemma.

\begin{lemma}\label{l2:diag}
Let $x_1,x_2,\dots$ be torsion points of $\T^N$. For $h\in\Z^N$, set $\chi_n(h)=\eu(h\cdot x_n)$ and $q_n(h)=\ord\chi_n(h)$. After passing to a subsequence, there are a subgroup $\Gamma\subseteq\Z^N$ and a homomorphism $\chi$ from $\Gamma$ to the group $U_L$ of $L$-th roots of unity, $L$ the order of $\chi$, such that $\chi_n|_\Gamma=\chi$ for all $n$ and $q_n(h)\to\infty$ for every $h\notin\Gamma$. In particular $\hat\nu_{x_n}(h)\to0$ for $h\notin\Gamma$, and for $h\in\Gamma$, $q_n(h)=\ord\chi(h)$ divides $L$.
\end{lemma}

\begin{proof}
Every sequence of positive integers has a subsequence that is constant or tends to $\infty$. Enumerating $\Z^N$, a diagonal argument gives a subsequence along which, for every $h$, $q_n(h)$ is eventually constant or tends to $\infty$. Let $\Gamma$ be the set of $h$ for which it is bounded. It is a subgroup, since $q_n(-h)=q_n(h)$ and $q_n(h+h')$ divides $\operatorname{lcm}(q_n(h),q_n(h'))$. On a basis of $\Gamma$ the $\chi_n$ take only finitely many values, so a further subsequence makes $\chi_n|_\Gamma$ independent of $n$. The last assertions follow from \eqref{e2:fourier}, as $|\mob(q)/\varphi(q)|\le1/\varphi(q)$.
\end{proof}

\begin{lemma}[{\cite[Cor.~2]{Smyth1981}}; {\cite[Prop.~2.21]{McKeeSmyth2021}}]\label{l2:vertex}
Let $P=\sum_u p_uY^u\in\C[Y_1^{\pm1},\dots,Y_d^{\pm1}]$ be nonzero. If $v$ is a vertex of the Newton polytope of $P$, then $\mm(P)\ge\log|p_v|$.
\end{lemma}

Smyth \cite{Smyth1981} states Lemma~\ref{l2:vertex} for polynomials, and McKee and Smyth \cite[Prop.~2.21]{McKeeSmyth2021} for Laurent polynomials.

\begin{theorem}[Boyd {\cite[Thm.~1]{Boyd1981}}, Smyth {\cite[Cor.~1]{Smyth1981}}; {\cite[Prop.~2.10]{McKeeSmyth2021}}]\label{t2:boydsmyth}
Let $F\in\Z[Y_1^{\pm1},\dots,Y_d^{\pm1}]$ be nonzero. Then $\mm(F)=0$ if and only if
\[
F=\pm Y^{b}\prod_{j=1}^r\Phi_{m_j}\bigl(Y^{v_j}\bigr)
\]
for some $b\in\Z^d$, $r\ge0$, $m_j\ge1$ and primitive $v_j\in\Z^d$, where $\Phi_m$ is the $m$-th cyclotomic polynomial.
\end{theorem}

Boyd and Smyth \cite{Boyd1981,Smyth1981} state Theorem~\ref{t2:boydsmyth} for polynomials. The Laurent case follows on multiplying by a monomial, which does not change $\mm$.

\subsection{Span}\label{s2:span}
For a monic polynomial $f\in\Z[x]$ with only real roots, $\spn(f)$ is the value of the largest root minus the smallest root. We defined small-span polynomials and their equivalence in \S\ref{s1:intro} (this is the span-equivalence of \cite[p.~279]{McKeeSmyth2021}). By Theorem~\ref{t2:kron}, the cosine polynomials are the minimal polynomials of the translates $\Theta_q+b$, $b\in\Z$. A small-span $f$ is \emph{abelian} if its roots are cyclotomic integers, equivalently if its Galois group is abelian. Hence, cosine polynomials are abelian. Finally, note that McKee and Smyth \cite[\S21.3, p.~366]{McKeeSmyth2021} call a small-span polynomial cyclotomic if all its zeros lie in $[-2,2]$, that is, if it is the minimal polynomial of some $\Theta_q$. We do \textit{not} use the word in that sense.

\begin{lemma}\label{l2:span}
An orbit of degree greater than or equal to $2$ lies in $\E a$ for some $a\in\R$ if and only if its minimal polynomial is small-span. No orbit of degree greater than or equal to $2$ in $\E a$ contains both $a-2$ and $a+2$.
\end{lemma}

\begin{proof}
For the second claim, suppose $a-2$ and $a+2$ lie in a common orbit in $\E a$. By transitivity, we have some $\sigma$ in the Galois group of the splitting field with $\sigma(a-2)=a+2$, and since $\sigma$ fixes $\Q$ we get $\sigma(a+2)=\sigma(a-2)+4=a+6$, a conjugate lying outside $\E a$. For the first claim, if the orbit has span less than $4$ then it lies in $\E a$ with $a$ the average of its least and greatest elements. Conversely, an orbit in $\E a$ has span at most $4$, with equality only if it contains both $a-2$ and $a+2$, which the second claim forbids.
\end{proof}

\section{Proof of main theorem}\label{s3:main}
We restate Theorem A and reduce it to a statement about limit distributions of orbits.

\begin{theorem}[Theorem A]\label{t3:main}
Let $E\subset\C$ be compact with $\operatorname{cap}(E)=1$. Then $E$ contains infinitely many orbits of cyclotomic integers if and only if $\operatorname{supp}\mu_E$ is $b+\T$, $b+[-2,2]$ or $b+i[-2,2]$ for some $b\in\Z$.
\end{theorem}

The forward direction will follow from the next theorem, since orbits of cyclotomic integers in $E$ equidistribute to $\mu_E$ (Corollary~\ref{t2:equi}):

\begin{theorem}\label{t3:limit}
Let $\alpha_1,\alpha_2,\dots$ be cyclotomic integers of bounded house in pairwise distinct orbits, and suppose that $\rho_{\alpha_n}\to\rho$ weakly. Let $S=\operatorname{supp}\rho$. Then $\operatorname{cap}(S)\ge1$, with equality if and only if $S$ is $b+\T$, $b+[-2,2]$ or $b+i[-2,2]$ for some $b\in\Z$, and in that case $\rho=\mu_S$.
\end{theorem}

For a Laurent polynomial $G\in\C[Y_1^{\pm1},\dots,Y_r^{\pm1}]$ we write $G_*\Haar$ for the push-forward of Haar measure on $\T^r$ under $Y\mapsto G(Y)$, and $G^\Delta(Y,Y')=G(Y)-G(Y')\in\C[Y^{\pm1},Y'^{\pm1}]$ (which is a polynomial in $2r$ variables). If $G$ has coefficients in $\Q(\zeta_M)$, then $\sigma\in\Gal(\Q(\zeta_M)/\Q)$ acts on $G$ through its coefficients. For $y\in\R^r$ and $Y\in(\C^\times)^r$ set $\eu(y)Y=(\eu(y_1)Y_1,\dots,\eu(y_r)Y_r)$.

\subsection{Two technical lemmas}

We need two more lemmas before we can prove our main result. The first is a duality-type condition on the coefficients of certain complex polynomials. 
\begin{lemma}\label{l3:selfinv}
Let $f=\sum_{i=0}^{N}a_it^i\in\C[t]$ with $N\ge1$ and $a_Na_0\ne0$, and suppose all roots of $f$ lie on $\T$. Then there is $\kappa\in\C$ with $|\kappa|=1$ and $\overline{a_{N-i}}=\kappa a_i$ for $0\le i\le N$.
\end{lemma}

\begin{proof}
Let $f=a_N\prod_{j=1}^N(t-\tau_j)$ with $|\tau_j|=1$. We have $\overline{\tau_j}=\tau_j^{-1}$ and $1-\overline{\tau_j}t=-\overline{\tau_j}(t-\tau_j)$. Hence
\[
\sum_{i=0}^N\overline{a_{N-i}}\,t^i=t^N\,\overline{f(1/\overline t)}=\overline{a_N}\prod_j(1-\overline{\tau_j}t)=\kappa f(t),\qquad \kappa=\frac{\overline{a_N}}{a_N}\prod_j(-\overline{\tau_j}),
\]
and $|\kappa|=1$ which after comparing coefficients is our desired result.
\end{proof}

The next lemma is a Chebyshev-type rigidity statement: up to an additive constant, the only Laurent polynomials real on $\T$ whose extreme level sets lie on $\T$ are $st^n+\overline st^{-n}$.
\begin{lemma}\label{l3:cheb}
Let $Q=\sum_{k=-n}^nq_kt^k\in\C[t^{\pm1}]$ with $n\ge1$ and $q_n\ne0$, real-valued on $\T$, and let $A=\min_\T Q$ and $B=\max_\T Q$. Suppose that all roots of the polynomials $t^n(Q-A)$ and $t^n(Q-B)$ lie on $\T$. Then $Q=q_0+st^n+\overline st^{-n}$ with $|s|=(B-A)/4$.
\end{lemma}

\begin{proof}
As $Q$ is real on $\T$, $q_{-k}=\overline{q_k}$. In particular $q_{-n}\ne0$, and $A<B$. Set $P_A=t^n(Q-A)$ and $P_B=t^n(Q-B)$, both polynomials of degree $2n$ with leading coefficient $q_n$ and constant term $q_{-n}\ne0$. Let $D=t^n\sum_kkq_kt^k$ be a polynomial of degree $2n$ with leading coefficient $nq_n$ and constant term $-nq_{-n}\ne0$. For real $\theta$, let $g(\theta)=Q(\eu(\theta))$. Then $g'(\theta)=2\pi i\sum_kkq_k\eu(k\theta)$, so $P_B(\eu(\theta))=\eu(n\theta)(g(\theta)-B)$ and $D(\eu(\theta))=(2\pi i)^{-1}\eu(n\theta)g'(\theta)$. As $\theta\mapsto\eu(\theta)$ is locally biholomorphic, the multiplicity of a root $\eu(\theta_0)$ of $P_B$ (resp.\ $D$) is the order of vanishing of the real-analytic function $g-B$ (resp.\ $g'$) at $\theta_0$.

Every root of $P_B$ is some $\eu(\theta_0)$ with $g(\theta_0)=B=\max g$. Since $g-B\le0$ and $g\not\equiv B$, the order $k$ of vanishing of $g-B$ at $\theta_0$ is even and finite, and $g'$ vanishes to order exactly $k-1$ there. Let $p$ be the number of distinct roots of $P_B$. Their multiplicities are even and sum to $2n$, so $p\le n$, and $D$ vanishes at them to total order $2n-p\ge n$. Likewise $P_A$ has $p'\le n$ distinct roots, at which $D$ vanishes to total order $2n-p'\ge n$. These $p+p'$ points are distinct, and $D$ has exactly $2n$ roots counted with multiplicity. Hence, $p=p'=n$, every root of $P_AP_B$ is a double root, and the roots of $D$ are exactly these $2n$ points, all simple. So $D^2$ and $P_AP_B$, both of degree $4n$, have the same roots with the same multiplicities, and comparing leading coefficients, $D^2=n^2P_AP_B$. Dividing by $t^{2n}$,
\[
\Bigl(\sum_kkq_kt^k\Bigr)^2=n^2(Q-A)(Q-B)\qquad\text{in }\C[t^{\pm1}].
\]
Let $L=B-A$ and $\tilde Q=Q-(A+B)/2=\sum_ks_kt^k$, so $s_k=q_k$ for $k\ne0$, and $(Q-A)(Q-B)=\tilde Q^2-L^2/4$. Then $n^2\tilde Q^2-(\sum_kks_kt^k)^2=n^2L^2/4$, that is,
\[
\Bigl(\sum_k(n-k)s_kt^k\Bigr)\Bigl(\sum_k(n+k)s_kt^k\Bigr)=\frac{n^2L^2}4\ne0 .
\]
So both factors are units of $\C[t^{\pm1}]$, i.e.\ monomials. The left factor has the nonzero coefficient $2ns_{-n}$ at $t^{-n}$, so $(n-k)s_k=0$ for $k\ne-n$, i.e.\ $s_k=0$ for $-n<k<n$. Thus $\tilde Q=s_nt^n+\overline{s_n}t^{-n}$. In particular $s_0=0$, so $(A+B)/2=q_0$. The product is $4n^2|s_n|^2=n^2L^2/4$, so $|s_n|=L/4$. Take $s=s_n=q_n$.
\end{proof}

\subsection{Proof of Theorem A}\label{s3:thmA}
The backward direction is a direct construction, and the forward direction follows from Theorem~\ref{t3:limit}, proved in \S\ref{s3:proofs}.

\emph{The backward implication.} Let $K=\operatorname{supp}\mu_E\subset E$. For a root of unity $\zeta$, the numbers $b+\zeta$, $b+\zeta+\zeta^{-1}$ and $b+i(\zeta+\zeta^{-1})$ are cyclotomic integers. Their conjugates are $b+\zeta'$, $b+\zeta'+\zeta'^{-1}$ and $b\pm i(\zeta'+\zeta'^{-1})$ with $\zeta'$ a conjugate of $\zeta$, so they lie in $b+\T$, $b+[-2,2]$ and $b+i[-2,2]$ respectively. Each family contains infinitely many distinct numbers (take $\zeta=\zeta_q$, $q\ge1$), and finitely many orbits contain only finitely many numbers. So $K$, and hence $E$, contains infinitely many orbits of cyclotomic integers. Conversely, if the orbit of an algebraic integer $\alpha$ is contained in one of the three sets, then $\alpha$ is of this form. For $b+\T$ and $b+[-2,2]$ this is Theorem~\ref{t2:kron} applied to $\alpha-b$. For $b+i[-2,2]$, let $\gamma=\alpha-b$. Then $-\gamma^2-2$ is an algebraic integer with all conjugates in $[-2,2]$, so $-\gamma^2-2=w+w^{-1}$ with $w$ a root of unity (Theorem~\ref{t2:kron}\textup{(\ref{t2:kron:b})}), hence $-\gamma^2=(u+u^{-1})^2$ with $u^2=w$, and $\gamma=\pm i(u+u^{-1})=i(\zeta+\zeta^{-1})$ with $\zeta=\pm u$.

\emph{The forward implication.} Let $\alpha_1,\alpha_2,\dots$ be cyclotomic integers in pairwise distinct orbits contained in $E$. Their houses are at most $\max_{z\in E}|z|$, and $\rho_{\alpha_n}\to\mu_E$ by Corollary~\ref{t2:equi}. By Theorem~\ref{t3:limit} with $\rho=\mu_E$, $\operatorname{cap}(\operatorname{supp}\mu_E)\ge1$. As $\operatorname{supp}\mu_E\subset E$ and $\operatorname{cap}(E)=1$, equality holds, so $\operatorname{supp}\mu_E$ is one of the three sets.

\subsection{Proof of Theorem~\ref{t3:limit}}\label{s3:proofs}
The inequality is quick, and the case of equality takes four steps. Write $\rho_n=\rho_{\alpha_n}$. By Theorem~\ref{t2:serre}, $\operatorname{cap}(S)\ge1$. The three sets have capacity $1$ (Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:disc}),(\ref{t2:cap:interval})}). Conversely, suppose $\operatorname{cap}(S)=1$. Then $\rho=\mu_S$ by Theorem~\ref{t2:serre}. Thus $S$ is compact, $\operatorname{supp}\mu_S=S$, and $\rho_n\to\mu_S$. We show in Steps~1--4 that $S$ is one of the three sets. We will pass to subsequences freely.

\emph{Step 1 (Loxton and torus equidistribution).} As the houses $\house(\alpha_n)$ are bounded, Theorem~\ref{t2:loxton} gives $\alpha_n=\sum_{j=1}^{N_n}\zeta_{m_n}^{k_{n,j}}$ with $N_n$ bounded. Pass to a subsequence with $N_n=N$ constant. Here $m_n$ is the least common multiple of the orders of the roots of unity used, and $k_n=(k_{n,1},\dots,k_{n,N})\in\Z^N$. The point $x_n=k_n/m_n\in\T^N$ has order $m_n$: if $tx_n=0$ then $t$ is divisible by the order of every $\zeta_{m_n}^{k_{n,j}}$, hence by $m_n$. Set $\Sigma(x)=\sum_{j=1}^N\eu(x_j)$ on $\T^N$. As $\Q(\alpha_n)\subset\Q(\zeta_{m_n})$, every embedding of $\Q(\alpha_n)$ is the restriction of exactly $[\Q(\zeta_{m_n}):\Q(\alpha_n)]$ of the automorphisms $\sigma_t\colon\zeta_{m_n}\mapsto\zeta_{m_n}^t$, $t\in(\Z/m_n)^\times$, and $\sigma_t(\alpha_n)=\Sigma(tx_n)$. Hence $\rho_n=\Sigma_*\nu_{x_n}$, with $\nu_{x_n}$ the uniform measure on the Galois orbit of $x_n$ (\S\ref{s2:tori}).

Apply Lemma~\ref{l2:diag} to $(x_n)$, and let $\Gamma$, $\chi$ and $L$ be as there. The values of $\chi=\chi_n|_\Gamma$ are $m_n$-th roots of unity, so $L\mid m_n$. For $h\in\Gamma$, \eqref{e2:fourier} and \eqref{e2:ram} with modulus $L$ (writing $\chi(h)=\eu(a/L)$ and using $c_L(-a)=c_L(a)$) give $\hat\nu_{x_n}(h)=\varphi(L)^{-1}\sum_{t\in(\Z/L)^\times}\chi(h)^{-t}$, while for $h\notin\Gamma$, $\hat\nu_{x_n}(h)\to0$. Since trigonometric polynomials are dense in $C(\T^N)$, $\nu_{x_n}\to\nu$ weakly, where
\[
\nu=\frac1{\varphi(L)}\sum_{t\in(\Z/L)^\times}\Haar(W_t),\qquad W_t=\{x\in\T^N:\eu(h\cdot x)=\chi(h)^t\ \text{for all }h\in\Gamma\}.
\]
Indeed, let $V=\{x\in\T^N:\eu(h\cdot x)=1\text{ for all }h\in\Gamma\}$, a closed subgroup with annihilator $V^\perp=\Gamma$ (Pontryagin duality). The group $U_\infty$ of all roots of unity is divisible, hence an injective $\Z$-module, so the character $\chi^t$ extends to a homomorphism $\Z^N\to U_\infty$. Thus $\chi^t(h)=\eu(h\cdot x_t)$ for a torsion point $x_t$, $W_t=x_t+V$, and $\widehat{\Haar(W_t)}(h)=\eu(-h\cdot x_t)\one_\Gamma(h)=\chi(h)^{-t}\one_\Gamma(h)$.

Let $V^0$ be the identity component of $V$, a subtorus of dimension $r\ge0$ with $|V/V^0|<\infty$. Each $W_t$ is a union of $|V/V^0|$ cosets of $V^0$, and each such coset contains a torsion point: if $x\in W_t$ and $k=|V/V^0|$, then $k(x-x_t)\in V^0$, so $k(x-x_t)=ky$ with $y\in V^0$ ($V^0$ is divisible), and $x-y\in x+V^0$ satisfies $k(x-y)=kx_t$, which is torsion. So $\nu$ is the uniform average of the Haar measures of the cosets in a finite multiset $\cC$ of cosets of $V^0$ (one entry for each pair of $t$ and a component of $W_t$). Fix a torsion point $c$ in each coset of $\cC$ and denote the coset by $c$. Let $M$ be a common multiple of $L$ and of the orders of these points. As $V^0$ is a subtorus of dimension $r$, we can fix an integer $N\times r$ matrix $\Lambda$ with rows $\omega_1,\dots,\omega_N$ such that $y\mapsto\Lambda y$ is an isomorphism $\T^r\to V^0$, and set
\[
G_c(Y)=\Sigma(c+\Lambda y)=\sum_{j=1}^N\eu(c_j)\,Y^{\omega_j}=\sum_{v\in\Z^r}\psi_v(c)\,Y^v,\qquad Y=(\eu(y_1),\dots,\eu(y_r)),
\]
a Laurent polynomial with coefficients $\psi_v(c)=\sum_{j:\omega_j=v}\eu(c_j)\in\Z[\zeta_M]$. Since $\rho_n=\Sigma_*\nu_{x_n}\to\Sigma_*\nu$ and $\rho_n\to\mu_S$,
\begin{equation}\label{e3:avg}
\mu_S=\frac1{|\cC|}\sum_{c\in\cC}\nu_c,\qquad \nu_c=(G_c)_*\Haar .
\end{equation}

\emph{Galois action.} Let $s\in\Z$ be coprime to $M$ and to $|V/V^0|$. By the Chinese remainder theorem every class of $(\Z/M)^\times$ contains such an $s$, so every $\sigma\in\Gal(\Q(\zeta_M)/\Q)$ is $\sigma_s\colon\zeta_M\mapsto\zeta_M^s$ for such an $s$. Multiplication by $s$ maps $W_t$ into $W_{st}$. It maps $V^0$ onto itself ($V^0$ is divisible) and is bijective on $V/V^0$ (a group of order prime to $s$), so it maps $V$ onto $V$ and the components of $W_t=x_t+V$ bijectively onto those of $W_{st}=sx_t+V$. Also, $t\mapsto st$ permutes $(\Z/L)^\times$, as $L\mid M$. So $c\mapsto sc+V^0$ is a permutation $\pi_s$ of the multiset $\cC$. Moreover $G_{sc}(Y)=\sum_j\eu(sc_j)Y^{\omega_j}=(\sigma_sG_c)(Y)$, as $\eu(c_j)\in U_M$. The chosen point of the coset $\pi_s(c)$ is $sc+\Lambda y_0$ for some $y_0\in\T^r$, so
\begin{equation}\label{e3:gal}
G_{\pi_s(c)}(Y)=(\sigma_sG_c)(\eu(y_0)Y).
\end{equation}

\emph{Step 2 (energy).} By Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:atoms})}, $\mu_S$ has no atoms. A constant $G_c$ would make $\nu_c$ a point mass and give $\mu_S$ an atom of mass $\ge1/|\cC|$ by \eqref{e3:avg}. So every $G_c$ is non-constant. In particular $r\ge1$ and $G_c^\Delta\ne0$.

(a) By \eqref{e3:avg}, $\nu_c\le|\cC|\mu_S$, so $\nu_c$ is a probability measure on $S$. As $\operatorname{cap}(S)=1$, $I(\nu_c)\le0$, with equality only if $\nu_c=\mu_S$ (Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:unique})}).

(b) As $\log|z-z'|$ is bounded above on bounded sets, the definition of the push-forward gives
\[
I(\nu_c)=\int_{\T^r}\int_{\T^r}\log|G_c(Y)-G_c(Y')|\,dY\,dY'=\mm(G_c^\Delta).
\]
The value $\mm(H(\eu(y_0)Y)-H(\eu(y_0)Y'))=\mm(H^\Delta)$ does not depend on $y_0$, by invariance of Haar measure on $\T^{2r}$ under $(y,y')\mapsto(y+y_0,y'+y_0)$. So by \eqref{e3:gal}, for each $s$ as above, $\sum_c\mm(G_c^\Delta)=\sum_c\mm(G_{\pi_s(c)}^\Delta)=\sum_c\mm((\sigma_sG_c)^\Delta)$. Averaging over $\Gal(\Q(\zeta_M)/\Q)$,
\[
\sum_{c\in\cC}I(\nu_c)=\sum_{c\in\cC}\frac1{\varphi(M)}\sum_{\sigma}\mm(\sigma G_c^\Delta).
\]
Fix $c$ and a vertex $u_c$ of the Newton polytope of $G_c^\Delta$, with coefficient $p_c\in\Z[\zeta_M]\setminus\{0\}$. Since $\sigma$ acts on coefficients, $\sigma G_c^\Delta$ has the same support, the same vertex $u_c$, and coefficient $\sigma(p_c)$ there. By Lemma~\ref{l2:vertex},
\[
\frac1{\varphi(M)}\sum_\sigma\mm(\sigma G_c^\Delta)\ \ge\ \frac1{\varphi(M)}\sum_\sigma\log|\sigma(p_c)|=\frac{\log\bigl|\Nm_{\Q(\zeta_M)/\Q}(p_c)\bigr|}{\varphi(M)}\ \ge\ 0,
\]
since the norm of the nonzero algebraic integer $p_c$ is a nonzero rational integer.

By (a) every $I(\nu_c)$ is $\le0$, and by (b) their sum is $\ge0$. So $I(\nu_c)=0$ and $\nu_c=\mu_S$ for every $c\in\cC$. By \eqref{e3:gal} and the translation invariance of Haar measure, $(\sigma G_c)_*\Haar=(G_{\pi_s(c)})_*\Haar=\mu_S$ for every $c$ and every $\sigma=\sigma_s$.

\emph{Step 3 (reduction to one variable).} Fix $c\in\cC$ and set $G=G_c$. By Step 2, for every $\sigma$,
\begin{equation}\label{e3:zero}
(\sigma G)_*\Haar=\mu_S,\qquad \mm\bigl((\sigma G)^\Delta\bigr)=I(\mu_S)=\log\operatorname{cap}(S)=0 .
\end{equation}
The ring $R_n=\C[X_1^{\pm1},\dots,X_n^{\pm1}]$ is a unique factorization domain with units $aX^b$ ($a\in\C^\times$, $b\in\Z^n$), and for primitive $v\in\Z^n$ and $\xi\in\C^\times$ the binomial $X^v-\xi$ is prime, being the image of $X_1-\xi$ under the automorphism $X^u\mapsto X^{uU}$, $U\in GL_n(\Z)$ with top row $v$. Now let $F\in\Z[\zeta_M][X^{\pm1}]$ be nonzero with $\mm(\sigma F)=0$ for all $\sigma$. Then $\prod_\sigma\sigma F\in\Z[X^{\pm1}]$ is nonzero with Mahler measure $\sum_\sigma\mm(\sigma F)=0$. By Theorem~\ref{t2:boydsmyth} and $\Phi_m(X^v)=\prod_\xi(X^v-\xi)$ (product over the primitive $m$-th roots of unity $\xi$), it is a unit times a product of binomials $X^v-\xi$ with $v$ primitive and $\xi$ a root of unity. As $F$ divides this product,
\begin{equation}\label{e3:binom}
F=CX^\ell\prod_{j=1}^J(X^{v_j}-\xi_j),\qquad C\in\C^\times,\ \ell\in\Z^n,\ v_j\in\Z^n\text{ primitive},\ \xi_j\text{ roots of unity}.
\end{equation}

(i) \emph{$G$ factors through a character.} Apply \eqref{e3:binom} to $F=G^\Delta$ ($n=2r$, $X=(Y,Y')$), and write $v_j=(u_j,u'_j)$ and $\ell=(\ell_1,\ell_2)$. Substituting $Y'=Y$ gives, in the domain $R_r$,
\[
0=G^\Delta(Y,Y)=C\,Y^{\ell_1+\ell_2}\prod_j\bigl(Y^{u_j+u'_j}-\xi_j\bigr).
\]
So some factor vanishes: $u'_j=-u_j$ and $\xi_j=1$. Then $u:=u_j\in\Z^r$ is primitive (as $v_j$ is), and $G^\Delta$ vanishes wherever $Y^u=Y'^u$. Hence $G(\tau Y)=G(Y)$ for all $Y$ and all $\tau$ in the subgroup $T_u=\{\tau\in(\C^\times)^r:\tau^u=1\}$, so $\psi_v(c)(\tau^v-1)=0$ on $T_u$. If $v\notin\Z u$, then $\tau^v\not\equiv1$ on $T_u$. Indeed, let $U\in GL_r(\Z)$ have rows $u^{(1)}=u,u^{(2)},\dots,u^{(r)}$. In the coordinates $\tau^{u^{(i)}}$, $T_u=\{1\}\times(\C^\times)^{r-1}$, and $v=\sum_ia_iu^{(i)}$ with some $a_i\ne0$, $i\ge2$. Therefore $\psi_v(c)=0$ for $v\notin\Z u$, and
\[
G(Y)=P(Y^u),\qquad P(t)=\sum_k\beta_kt^k\in\Z[\zeta_M][t^{\pm1}],\quad \beta_k=\psi_{ku}(c).
\]
$P$ is non-constant. The homomorphism $\T^r\to\T$, $Y\mapsto Y^u$, is onto, so it maps Haar measure to Haar measure. The same holds for $\T^{2r}\to\T^2$, $(Y,Y')\mapsto(Y^u,Y'^u)$. As $(\sigma G)(Y)=(\sigma P)(Y^u)$, \eqref{e3:zero} gives
\[
(\sigma P)_*\Haar(\T)=\mu_S,\qquad \mm\bigl((\sigma P)^\Delta\bigr)=0\qquad\text{for every }\sigma .
\]
Since $P$ is continuous and Haar measure on $\T$ has full support, $S=\operatorname{supp}\mu_S=P(\T)$, a connected compact set with more than one point. In particular $S$ is infinite.

(ii) \emph{Level sets.} Apply \eqref{e3:binom} to $F=P^\Delta$ ($n=2$, $X=(t,t')$): $P(t)-P(t')=C\,t^{\ell_1}t'^{\ell_2}\prod_j(t^{a_j}t'^{a'_j}-\xi_j)$. Let $w\in S$ and choose $t'\in\T$ with $P(t')=w$. As Laurent polynomials in $t$,
\[
P(t)-w=C\,t'^{\ell_2}\,t^{\ell_1}\prod_j\bigl(t^{a_j}t'^{a'_j}-\xi_j\bigr).
\]
A factor with $a_j=0$ is a constant, nonzero because $P-w\ne0$. A factor with $a_j\ne0$ vanishes only where $t^{a_j}=\xi_jt'^{-a'_j}$, which has modulus $1$. Hence:
\begin{equation}\label{e3:roots}
\text{for every }w\in S,\text{ all zeros of }P-w\text{ in }\C^\times\text{ lie on }\T.
\end{equation}

(iii) \emph{The shape of $P$.} Let $n_+=\max(\{k\ge1:\beta_k\ne0\}\cup\{0\})$ and $n_-=\max(\{k\ge1:\beta_{-k}\ne0\}\cup\{0\})$. Replacing $u$ by $-u$ (that is, $P(t)$ by $P(t^{-1})$) we may assume $n_+\ge n_-$, and then $n_+\ge1$. For $w\in\C$ let $f_w=t^{n_-}(P-w)\in\C[t]$, of degree $n_++n_-$. Its coefficient of $t^{k+n_-}$ is $\beta_k$ for $k\ne0$ and $\beta_0-w$ for $k=0$. If $w\in S$ and $f_w(0)\ne0$, then by \eqref{e3:roots} and Lemma~\ref{l3:selfinv} there is $\kappa_w$ with $|\kappa_w|=1$ such that the coefficients $a_i$ of $f_w$ satisfy $\overline{a_{n_++n_--i}}=\kappa_wa_i$ for $0\le i\le n_++n_-$. We call this the pair $i$. Only the coefficient $a_{n_-}=\beta_0-w$ of $f_w$ depends on $w$, and the pair $i=n_-$ links it to $a_{n_+}$. We distinguish three cases according to how $n_-$ compares with $0$ and $n_+$.

\emph{Case $0<n_-<n_+$.} Then $f_w(0)=\beta_{-n_-}\ne0$ for all $w$. The pair $i=0$ gives $\overline{\beta_{n_+}}=\kappa_w\beta_{-n_-}$, so $\kappa_w=\kappa$ does not depend on $w$. The pair $i=n_-$ gives $\overline{\beta_{n_+-n_-}}=\kappa(\beta_0-w)$ (note $0<n_+-n_-<n_+$), which determines $w$. This contradicts the infinitude of $S$.

\emph{Case $n_-=0$.} For $w\in S\setminus\{\beta_0\}$ we have $f_w(0)=\beta_0-w\ne0$, and the pair $i=0$ gives $\overline{\beta_{n_+}}=\kappa_w(\beta_0-w)$, so $w\mapsto\kappa_w$ is injective on the infinite set $S\setminus\{\beta_0\}$. If $\beta_i\ne0$ for some $0<i<n_+$, the pair $i$ gives $\kappa_w=\overline{\beta_{n_+-i}}/\beta_i$, independent of $w$, a contradiction. Hence $P=\beta_0+\beta t^{n}$ with $n=n_+\ge1$ and $\beta=\beta_n\ne0$, and $S=\beta_0+|\beta|\,\T$.

\emph{Case $n_-=n_+=:n$.} Then $f_w(0)=\beta_{-n}\ne0$, and the pair $i=0$ gives $\kappa_w=\overline{\beta_n}/\beta_{-n}=:\kappa$ for all $w\in S$. The pair $i=n$ gives $\overline{\beta_0-w}=\kappa(\beta_0-w)$ for all $w\in S=P(\T)$. Choose $\gamma\in\R$ with $\kappa=\eu(-2\gamma)$. Then $Q=\eu(-\gamma)(P-\beta_0)$ is real-valued on $\T$, $Q=\sum_{k=-n}^nq_kt^k$ with $q_n\ne0$ and $q_0=0$, and for every $y\in Q(\T)$, in particular for $y=\min_\T Q$ and $y=\max_\T Q$, the polynomial $t^n(Q-y)=\eu(-\gamma)f_w$, $w=\beta_0+\eu(\gamma)y\in S$, has all roots on $\T$ by \eqref{e3:roots}. By Lemma~\ref{l3:cheb}, $Q=st^n+\overline st^{-n}$ with $s\ne0$. So $P=\beta_0+\eu(\gamma)(st^n+\overline st^{-n})$, and as $Q(\eu(\theta))=2|s|\cos(2\pi n\theta+\arg s)$, $S=\beta_0+\eu(\gamma)[-2|s|,2|s|]$.

\emph{Step 4 (integrality).} For $j\ge0$, by \eqref{e3:avg}--\eqref{e3:zero} and Step 3(i), $\int z^j\,d\mu_S=\int_\T P(t)^j\,dt$ is the constant coefficient of $P^j$, an element of $\Z[\zeta_M]$. For every $\sigma$ its image $\sigma\bigl(\int z^jd\mu_S\bigr)$ is the constant coefficient of $(\sigma P)^j$, which is $\int z^j\,d\bigl((\sigma P)_*\Haar\bigr)=\int z^j\,d\mu_S$. So $\int z^j\,d\mu_S$ is a rational algebraic integer:
\[
\int z^j\,d\mu_S\in\Z\qquad(j\ge0).
\]
In particular $b:=\beta_0=\int z\,d\mu_S\in\Z$. Recall that $\operatorname{cap}(S)=1$. If $P=\beta_0+\beta t^n$, then $S=b+|\beta|\T$ has capacity $|\beta|$ (Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:disc})}), so $S=b+\T$. Otherwise $S=b+\eu(\gamma)[-2|s|,2|s|]$ is a segment of length $4|s|$, so $|s|=\operatorname{cap}(S)=1$ (Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:mono}),(\ref{t2:cap:interval})}). Then
\[
\Z\ni\int(z-b)^2\,d\mu_S=\int_\T\eu(2\gamma)\bigl(st^n+\overline st^{-n}\bigr)^2dt=2|s|^2\eu(2\gamma)=2\eu(2\gamma),
\]
so $\eu(2\gamma)=\pm1$, $\eu(\gamma)\in\{\pm1,\pm i\}$, and $S=b+[-2,2]$ or $S=b+i[-2,2]$. This proves Theorem~\ref{t3:limit}.\qed

\section{A multitude of applications}\label{s4:app}
In this section, we apply Theorems~\ref{t3:main} and~\ref{t3:limit} to intervals, to orbits of bounded degree over $\Q^{\mathrm{ab}}$, to small-span polynomials and to dynamics.

\subsection{Intervals}\label{s4:int}
For real sets, Theorem~\ref{t3:main} takes the following form.
\begin{corollary}\label{c4:real}
Let $E\subset\R$ be compact with $\operatorname{cap}(E)=1$. Then $E$ contains infinitely many orbits of cyclotomic integers if and only if $E\supseteq[b-2,b+2]$ for some $b\in\Z$. In that case, $\operatorname{supp}\mu_E=[b-2,b+2]$.
\end{corollary}

\begin{proof}
If $E$ contains infinitely many orbits of cyclotomic integers, Theorem~\ref{t3:main} shows that $\operatorname{supp}\mu_E\subseteq E\subset\R$ is $b+\T$, $b+[-2,2]$ or $b+i[-2,2]$ with $b\in\Z$, hence $[b-2,b+2]$. Conversely, $[b-2,b+2]$ contains the infinitely many orbits $b+\Theta_q$ (Theorem~\ref{t2:kron}). If $E\supseteq[b-2,b+2]$, then $\lambda_b$ is a probability measure on $E$ with $I(\lambda_b)=0=\log\operatorname{cap}(E)$, so $\mu_E=\lambda_b$ (Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:unique})}) and $\operatorname{supp}\mu_E=[b-2,b+2]$.
\end{proof}

\begin{theorem}\label{t4:A}
Let $a\in\R\setminus\Z$. Then $\E a$ contains only finitely many orbits of cyclotomic integers. Equivalently, only finitely many cyclotomic integers have all their conjugates in $\E a$.
\end{theorem}

\begin{proof}
$\operatorname{cap}(\E a)=1$ (Lemma~\ref{l2:arcsine}). If $\E a$ contained infinitely many orbits of cyclotomic integers, Corollary~\ref{c4:real} would give $\E a\supseteq[b-2,b+2]$ with $b\in\Z$, so $a=b\in\Z$.
\end{proof}

Theorem~\ref{t4:A} also follows quickly from a theorem of Calegari, Morrison and Snyder. Let $\cas(\beta)=\int|z|^2\,d\rho_\beta$ be the Cassels height of an algebraic integer $\beta$ \cite[Def.~2.0.2]{CMS2011}.

\begin{remark}[A proof from \cite{CMS2011}]\label{r4:cms}
By \cite[Cor.~9.0.3]{CMS2011}, a real cyclotomic integer $\beta$ with $\cas(\beta)<9/4$ is, up to sign, conjugate to some $2\cos(2\pi/n)$, to $1+2\cos(2\pi/7)$ or to $2\cos(\pi/30)+2\cos(13\pi/30)$. By \S\ref{s2:orbits} we may take $0<a\le1/2$. Let $a<1/2$, and let $\alpha_n$ be pairwise non-conjugate cyclotomic integers with conjugates in $\E a$. By Corollary~\ref{t2:equi}, $\cas(\alpha_n)\to\int x^2\,d\lambda_a=a^2+2<9/4$. So the orbits of almost all $\alpha_n$ are of the form $\pm\Theta_q\subset[-2,2]$, and $\lambda_a$ would be supported on $[-2,2]$, which is false.

For $a=1/2$: if $x=\frac12+2\cos\theta$ then $2+x-x^2=\frac14-2\cos2\theta$, so $x\mapsto2+x-x^2$ maps orbits of cyclotomic integers in $\E{1/2}$ to such orbits in $\E{1/4}$, and each image orbit comes from at most two orbits. Alternatively, Calegari and Guo \cite[Prop.~4.3]{CalegariGuo2018} extend the classification of \cite[Cor.~9.0.3]{CMS2011} to $\cas(\beta)<14/5$, and then the argument for $a<1/2$ applies to $a=1/2$ as well.
\end{remark}

\begin{remark}[Circles, discs and vertical segments]\label{r4:shapes}
For these sets the finiteness in Theorem~\ref{t3:main} also follows quickly from known results. Let $E$ be a circle $\{|z-c|=1\}$, a disc $\{|z-c|\le1\}$ or a segment $c+i[-2,2]$, with $c\in\C\setminus\Z$, and suppose that $E$ contains infinitely many orbits of cyclotomic integers $\alpha_n$. As $\operatorname{cap}(E)=1$, $\rho_{\alpha_n}\to\mu_E$ (Corollary~\ref{t2:equi}). As each $\rho_{\alpha_n}$ is invariant under complex conjugation, so are $\mu_E$ and its support, which is the circle $c+\T$, resp.\ the segment (Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:disc})}, Lemma~\ref{l2:arcsine}\textup{(\ref{l2:arcsine:c})}). Hence $c=a\in\R$, and by \S\ref{s2:orbits} we may take $0<a\le1/2$.

(a) \emph{Circles and discs.} By Cassels \cite[Lemma~3, p.~116]{Cassels1969} (see also \cite[\S1.1]{MOS2022}), a cyclotomic integer $\beta$ with $\cas(\beta)<2$ is a sum of at most two roots of unity: $\beta=0$, or $\beta$ is a root of unity, or $\beta=\zeta'(1+\zeta)$ with $\zeta'$ a root of unity and $\zeta$ of some order $q\ge1$, and then $\cas(\beta)=2+2\mob(q)/\varphi(q)$ by \eqref{e2:ram}. So $\cas(\beta)\in\{0,1\}\cup[3/2,\infty)$ for every cyclotomic integer $\beta$. Compare \cite[Lemma~2, p.~116]{Cassels1969}. But $\cas(\alpha_n)\to\int|z|^2\,d\mu_E=\int_0^1|a+\eu(\theta)|^2\,d\theta=a^2+1\in(1,5/4]$, a contradiction. Compare Dubickas \cite[Thm.~1, p.~602]{Dubickas2020}: for every $a\in\R$ there are infinitely many $d$ such that the open disc with center $a$ and radius $1+(\log\log d)^2/(2\log d)$ contains an orbit of degree $d$.

(b) \emph{Vertical segments.} Let $\alpha$ be a cyclotomic integer with all conjugates in $a+i[-2,2]$. The field $\Q(\alpha)$ is Galois over $\Q$, so complex conjugation restricts to an automorphism of it, which commutes with every $\sigma\in\Gal(\Q(\alpha)/\Q)$. Hence $\sigma(\alpha+\overline\alpha)=\sigma(\alpha)+\overline{\sigma(\alpha)}=2a$ for every $\sigma$, so $2a\in\Z$ and $a=1/2$. Then $1-\alpha=\overline\alpha$, so $\alpha(1-\alpha)=|\alpha|^2\in[1/4,17/4]=\E{9/4}$, and likewise for every conjugate. So $\alpha(1-\alpha)$ is a cyclotomic integer whose orbit lies in $\E{9/4}$. Each such orbit comes from at most two orbits of $\alpha$, and Theorem~\ref{t4:A} with $9/4\notin\Z$ (which also follows from \cite{CMS2011}, Remark~\ref{r4:cms}) leaves only finitely many of them, a contradiction.
\end{remark}

\subsection{Bounded degree over \texorpdfstring{$\Q^{\mathrm{ab}}$}{Q-ab}}\label{s4:U}
Theorem~\ref{t4:A} extends to algebraic integers of bounded degree over $\Q^{\mathrm{ab}}$ (Theorem~\ref{t4:U}). Since $\int_0^1(2\cos2\pi\theta)^j\,d\theta$ equals $\binom{j}{j/2}$ for even $j$ and $0$ for odd $j$, the moments of the arcsine law $\lambda_a=\mu_{\E a}$ (Lemma~\ref{l2:arcsine}) are
\begin{equation}\label{e4:mom}
M_k(a):=\int x^k\,d\lambda_a(x)=\sum_{\substack{0\le j\le k\\ j\text{ even}}}\binom kj\binom j{j/2}a^{k-j}\qquad(k\ge0).
\end{equation}
The following arithmetic statement about limits of orbits of bounded degree over $\Q^{\mathrm{ab}}$ rests on the Ramanujan-sum identity \eqref{e2:ram}.

\begin{proposition}\label{p4:mom}
Let $C>0$, $d\ge1$ and $a\in\R$. Let $\alpha_1,\alpha_2,\dots$ be algebraic integers with $\house(\alpha_n)\le C$ and $[\Q^{\mathrm{ab}}(\alpha_n):\Q^{\mathrm{ab}}]\le d$, and suppose $\rho_{\alpha_n}\to\lambda_a$ weakly. Then $a\in\Z$.
\end{proposition}

\begin{proof}
Pass to a subsequence with $[\Q^{\mathrm{ab}}(\alpha_n):\Q^{\mathrm{ab}}]=r$ for all $n$. Let $X^r-e_{1,n}X^{r-1}+\dots+(-1)^re_{r,n}$ be the minimal polynomial of $\alpha_n$ over $\Q^{\mathrm{ab}}$. Each $e_{i,n}$ is a cyclotomic integer. An automorphism $\tau$ of $\C$ maps $\Q^{\mathrm{ab}}$ to itself, so $\tau(e_{i,n})$ is an elementary symmetric function of conjugates of $\alpha_n$, and $\house(e_{i,n})\le\binom riC^i$.

By Theorem~\ref{t2:loxton}, passing to a subsequence, we may fix $N\ge0$ and disjoint sets $J_1,\dots,J_r\subseteq\{1,\dots,N\}$ such that $e_{i,n}=\sum_{j\in J_i}\eu(x_{n,j})$ for a torsion point $x_n=(x_{n,1},\dots,x_{n,N})\in\T^N$. Let $m_n$ be its order. Let $\Sigma_i(x)=\sum_{j\in J_i}\eu(x_j)$ on $\T^N$ and $\Sigma=(\Sigma_1,\dots,\Sigma_r)$.

Let $F_n=\Q(\zeta_{m_n})$. The minimal polynomial of $\alpha_n$ over $\Q^{\mathrm{ab}}$ has coefficients in $F_n$ and is irreducible over $\Q^{\mathrm{ab}}\supseteq F_n$, so $[F_n(\alpha_n):F_n]=r$. For $k\ge1$ let $p_k\in\Z[c_1,\dots,c_r]$ express the $k$-th power sum of the roots of $X^r-c_1X^{r-1}+\dots+(-1)^rc_r$ in its coefficients. Then $\Tr_{F_n(\alpha_n)/F_n}(\alpha_n^k)=p_k(e_{1,n},\dots,e_{r,n})$. Applying $\Tr_{F_n/\Q}=\sum_{t\in(\Z/m_n)^\times}\sigma_t$, with $\sigma_t(\zeta_{m_n})=\zeta_{m_n}^t$ and $\sigma_t(e_{i,n})=\Sigma_i(tx_n)$, and using $[F_n(\alpha_n):\Q]=r\varphi(m_n)$,
\[
\int z^k\,d\rho_{\alpha_n}=\frac1{r\varphi(m_n)}\sum_{t\in(\Z/m_n)^\times}p_k\bigl(\Sigma(tx_n)\bigr)=\frac1r\sum_hb^{(k)}_h\,\frac{\mob(q_n(h))}{\varphi(q_n(h))},\qquad q_n(h)=\ord\eu(h\cdot x_n),
\]
where $p_k(\Sigma(x))=\sum_{h\in\Z^N}b^{(k)}_h\eu(h\cdot x)$ with $b^{(k)}_h\in\Z$, almost all $0$, and the second equality is \eqref{e2:ram}.

Pass to the subsequence of Lemma~\ref{l2:diag}, which does not depend on $k$. The $\rho_{\alpha_n}$ are supported in $\{|z|\le C\}$, so $\int z^k\,d\rho_{\alpha_n}\to M_k(a)$. Letting $n\to\infty$ in the finite sum above and using Lemma~\ref{l2:diag},
\[
M_k(a)=\frac1r\sum_{h\in\Gamma}b^{(k)}_h\,\frac{\mob(\ord\chi(h))}{\varphi(\ord\chi(h))}\ \in\ \frac1D\Z,\qquad D=r\varphi(L),
\]
for every $k\ge0$, since $\ord\chi(h)\mid L$ and hence $\varphi(\ord\chi(h))\mid\varphi(L)$. By \eqref{e4:mom}, $Da^k=DM_k(a)-\sum_{2\le j\le k,\ j\text{ even}}\binom kj\binom j{j/2}Da^{k-j}$, so by induction $Da^k\in\Z$ for all $k\ge0$. From $k=1$, $a\in\Q$. Writing $a=c/s$ in lowest terms, $s^k\mid D$ for all $k$, so $s=1$ and $a\in\Z$.
\end{proof}

\begin{theorem}\label{t4:U}
Let $a\in\R\setminus\Z$ and $d\ge1$. Only finitely many algebraic integers $\alpha$ with all conjugates in $\E a$ satisfy $[\Q^{\mathrm{ab}}(\alpha):\Q^{\mathrm{ab}}]\le d$.
\end{theorem}

\begin{proof}
Otherwise there are pairwise non-conjugate such $\alpha_1,\alpha_2,\dots$. By Corollary~\ref{t2:equi}, $\rho_{\alpha_n}\to\lambda_a$, and $\house(\alpha_n)\le|a|+2$. Proposition~\ref{p4:mom} gives $a\in\Z$, a contradiction.
\end{proof}

For $d=1$, Theorem~\ref{t4:U} is Theorem~\ref{t4:A}, by a proof that uses neither Theorem~\ref{t3:main} nor \cite{CMS2011}. It is specific to intervals, as it uses that the moments of $\lambda_a$ do not have bounded denominators when $a\notin\Z$. Theorem~\ref{t4:U} applies to $\alpha\in K\Q^{\mathrm{ab}}$ for any number field $K$ with $[K:\Q]\le d$, which may vary with $\alpha$.

By Theorems~\ref{t4:A} and~\ref{t4:U}, $\E a$ with $a\notin\Z$ contains infinitely many orbits if and only if it contains orbits of arbitrarily large degree over $\Q^{\mathrm{ab}}$. So Question~\ref{q1:robinson} concerns only such orbits.

\subsection{Uniformity and isolation}\label{s4:unif}
Theorem~\ref{t4:U} persists when $a$ varies in a compact set and $\E a$ is slightly enlarged.
\begin{theorem}\label{t4:unif}
Let $A\subset\R\setminus\Z$ be compact and $d\ge1$. There is $\varepsilon>0$ such that only finitely many algebraic integers $\alpha$ with $[\Q^{\mathrm{ab}}(\alpha):\Q^{\mathrm{ab}}]\le d$ have all their conjugates in $[a-2-\varepsilon,a+2+\varepsilon]$ for some $a\in A$. In particular, only finitely many orbits of cyclotomic integers lie in some $\E a$ with $a\in A$.
\end{theorem}

\begin{proof}
Suppose not. Then for every $n\ge1$ infinitely many such $\alpha$, in infinitely many orbits, exist for $\varepsilon=1/n$. Choose inductively $\alpha_n$, not conjugate to $\alpha_1,\dots,\alpha_{n-1}$, and $a_n\in A$, such that all conjugates of $\alpha_n$ lie in $I_n=[a_n-2-1/n,a_n+2+1/n]$. Then $\house(\alpha_n)\le\max_{a\in A}|a|+3$. Pass to a subsequence with $a_n\to a^*\in A$ and $\rho_{\alpha_n}\to\rho$ weakly. If $x\notin\E{a^*}$, an open neighborhood $U$ of $x$ is disjoint from $I_n$ for all large $n$, so $\rho(U)\le\liminf_n\rho_{\alpha_n}(U)=0$. Hence $\operatorname{supp}\rho\subseteq\E{a^*}$, a compact set of capacity $1$.

For $d=1$ we can use Theorem~\ref{t3:limit} directly. The $\alpha_n$ are cyclotomic integers, so by Theorem~\ref{t3:limit}, $1\le\operatorname{cap}(\operatorname{supp}\rho)\le\operatorname{cap}(\E{a^*})=1$, so $\operatorname{supp}\rho\subset\R$ is $[b-2,b+2]$ with $b\in\Z$. As $[b-2,b+2]\subseteq\E{a^*}$ and both have length $4$, $a^*=b\in\Z$, contradicting $A\cap\Z=\emptyset$.

For general $d$, Theorem~\ref{t2:serre} gives $1\le\operatorname{cap}(\operatorname{supp}\rho)\le\operatorname{cap}(\E{a^*})=1$, so $\rho=\mu_{\operatorname{supp}\rho}$ and $I(\rho)=0$. As $\rho$ is a probability measure on $\E{a^*}$, $\rho=\lambda_{a^*}$ (Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:unique})}). Proposition~\ref{p4:mom} gives $a^*\in\Z$, the same contradiction.
\end{proof}

Compactness of $A$ is needed, already for $d=1$ and $A=(0,1/2]$: $\min\Theta_q>-2$ for $q\ne2$, so every orbit $\Theta_q$, $q\ne2$, lies in $\E a$ for some $a\in(0,1/2]$. In the proof, $a_n\to a^*\in\Z$ is what this example produces, and Theorem~\ref{t3:limit} allows it: the limit is then $\lambda_{a^*}$.

The argument of Remark~\ref{r4:cms} gives the uniformity in Theorem~\ref{t4:unif} for $d=1$. If that uniformity fails for a compact $A\subset\R\setminus\Z$, the proof of Theorem~\ref{t4:unif} (its first paragraph and its last step) gives pairwise non-conjugate cyclotomic integers $\alpha_n$ with $\rho_{\alpha_n}\to\lambda_{a^*}$ for some $a^*\notin\Z$, and by \S\ref{s2:orbits} we may take $0<a^*\le1/2$. If $a^*<1/2$, then $\cas(\alpha_n)\to(a^*)^2+2<9/4$, and we conclude as in Remark~\ref{r4:cms}. If $a^*=1/2$, set $\beta_n=2+\alpha_n-\alpha_n^2$. These are cyclotomic integers. After passing to a subsequence they are pairwise non-conjugate, as each orbit of $\beta_n$ comes from at most two orbits of $\alpha_n$. Moreover $\rho_{\beta_n}$, the push-forward of $\rho_{\alpha_n}$ under $x\mapsto2+x-x^2$, tends to the push-forward of $\lambda_{1/2}$, which is $\lambda_{1/4}$. So $\cas(\beta_n)\to1/16+2=33/16<9/4$, and we conclude as in Remark~\ref{r4:cms}, with $\lambda_{1/4}$ in place of $\lambda_a$.

For a single $a$ this says that $\E a$ is isolated, in the following sense. For $a\notin\Z$ let $\varepsilon(a)$ be the supremum of the $\varepsilon\ge0$ such that only finitely many orbits of cyclotomic integers lie in $[a-2-\varepsilon,a+2+\varepsilon]$.

\begin{theorem}\label{t4:iso}
Let $a\in\R\setminus\Z$ and $\delta=\dist(a,\Z)$.
\begin{enumerate}
\item\label{t4:iso:a} $\varepsilon(a)>0$. More generally, for each $d\ge1$ some neighborhood $[a-2-\varepsilon,a+2+\varepsilon]$, $\varepsilon>0$, contains only finitely many orbits of degree $\le d$ over $\Q^{\mathrm{ab}}$.
\item\label{t4:iso:b} $\varepsilon(a)\le\delta$, and $[a-2-\delta,a+2+\delta]$ contains infinitely many orbits of cyclotomic integers.
\end{enumerate}
\end{theorem}

\begin{proof}
(\ref{t4:iso:a}) is Theorem~\ref{t4:unif} with $A=\{a\}$. (\ref{t4:iso:b}) Let $b\in\Z$ with $|a-b|=\delta$. Then $[a-2-\delta,a+2+\delta]\supseteq[b-2,b+2]$, which contains the infinitely many orbits $b+\Theta_q$ (Theorem~\ref{t2:kron}).
\end{proof}

Every interval of length $>4$ contains infinitely many orbits (Robinson \cite{Robinson1962,RobinsonMathZ1964}). So in Theorem~\ref{t4:iso}(\ref{t4:iso:a}) the bound on the degree over $\Q^{\mathrm{ab}}$ cannot be dropped.

\subsection{Small-span polynomials}\label{s4:span}
We prove Theorem~\ref{t1:cyc}, using the terminology of \S\ref{s1:intro} and \S\ref{s2:span}. By Lemma~\ref{l2:span}, the orbits of degree $\ge2$ lying in some $\E a$ are exactly the root sets of small-span polynomials.

\begin{question}[Capparelli--Del Fra--Sci\`o {\cite[\S6, p.~978, (iii)]{CDS2010}}]\label{q4:S}
Are there only finitely many equivalence classes of non-cosine small-span polynomials?
\end{question}

This is Problem~16.5 of \cite[p.~278]{McKeeSmyth2021}, stated there for totally real small-span algebraic integers, other than the $2\cos(2\pi/n)$, with all conjugates in $[-2,2.5)$. We read ``other than the $2\cos(2\pi/n)$'' up to conjugacy, since the conjugates of $2\cos(2\pi/n)$ also have all conjugates in $[-2,2]$. Every class has a representative with roots in $[-2,2.5)$ \cite[Exercise~16.4]{McKeeSmyth2021}.

The $158$ known non-cosine classes have degree at most $18$ and are listed in \cite[Appendix~A]{CDV2022}, whose authors expect the list to be complete. It is complete up to degree $15$ \cite{Robinson1964span,CDS2010,FRW2011}, and the classes of degree $18$ are due to \cite{ElOtmani2013}. For characteristic polynomials of integer symmetric matrices the answer is positive \cite[Thm.~3]{McKee2010}.

\begin{proposition}\label{p4:S}
If Question~\ref{q4:S} has a positive answer, then $\Irr_{\E a}$ is finite for every $a\in\R\setminus\Z$.
\end{proposition}

\begin{proof}
By Lemma~\ref{l2:span}, orbits of degree $\ge2$ in $\E a$ have small-span minimal polynomials. A fixed class has root sets $\pm S+b$, $b\in\Z$, with $S$ of fixed diameter, and only finitely many fit in $\E a$. So, under the hypothesis, only finitely many non-cosine orbits lie in $\E a$. A cosine orbit in $\E a$ is $\Theta_q+b$ with $b\in\Z$ (Theorem~\ref{t2:kron}), and only finitely many have $q\le2$. If $q\ge3$, Lemma~\ref{l2:theta} gives $b-a\le2-\max\Theta_q\le2-2\cos(4\pi/q)$ and $a-b\le2+\min\Theta_q\le2-2\cos(4\pi/q)$. As $\dist(a,\Z)>0$, $q$ is bounded, and for each $q$ finitely many $b$ occur.
\end{proof}

To prove Theorem~\ref{t4:cyc}, we measure how far a non-cosine polynomial is from being cosine. Let $f$ be small-span, with largest root $x_+$ and smallest root $x_-$, and let $\mathcal{A}(f)=[x_+-2,x_-+2]$. This interval has length $4-\spn(f)>0$, and the roots of $f$ lie in $\E a$ if and only if $a\in \mathcal{A}(f)$. Thus $f$ is cosine if and only if $\mathcal{A}(f)$ contains an integer. If $f$ is non-cosine, then $\mathcal{A}(f)\subset(k,k+1)$ for a unique $k\in\Z$, and we let $\delta(f)=\min\{x_+-2-k,\,k-1-x_-\}$ be the distance from $\mathcal{A}(f)$ to $\Z$.

\begin{lemma}\label{l4:norm}
Let $f$ be a non-cosine small-span polynomial and $\delta=\delta(f)$.
\begin{enumerate}
\item\label{l4:norm:a} $\delta$ depends only on the class of $f$, and $0<\delta<1/2$.
\item\label{l4:norm:b} $\spn(f)\ge3+2\delta$.
\item\label{l4:norm:c} $f$ is equivalent to a polynomial $g$ whose largest root is $2+\delta$ and whose roots lie in $(\delta-2,\delta+2]\subset\E\delta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(\ref{l4:norm:a}) Replacing the roots $\alpha$ by $\alpha+b$ ($b\in\Z$) translates $\mathcal{A}(f)$ by $b$, and replacing them by $-\alpha$ replaces $\mathcal{A}(f)$ by $-\mathcal{A}(f)$. Either way the two distances from $\mathcal{A}(f)$ to the integers adjacent to it are preserved or swapped. Both are positive, since $\mathcal{A}(f)$ is closed and contains no integer, and they add up to $1-|\mathcal{A}(f)|<1$, so their minimum is $<1/2$.

(\ref{l4:norm:b}) $|\mathcal{A}(f)|=1-(x_+-2-k)-(k-1-x_-)\le1-2\delta$, so $\spn(f)=4-|\mathcal{A}(f)|\ge3+2\delta$.

(\ref{l4:norm:c}) Translate so that $k=0$. If $x_+-2>-1-x_-$, replace each root $\alpha$ by $1-\alpha$. This maps $\mathcal{A}(f)$ to $1-\mathcal{A}(f)\subset(0,1)$ and the largest root to $1-x_-$, with $(1-x_-)-2=-1-x_-$. Now the largest root is $x_+=2+\delta$, and the smallest is $>x_+-4=\delta-2$.
\end{proof}

\begin{lemma}\label{l4:cms}
Let $f$ be a non-cosine abelian small-span polynomial with $\delta(f)<10/33$. Then $f$ is equivalent to $x^2-x-3$. Moreover $\delta(x^2-x-3)=(\sqrt{13}-3)/2<10/33$.
\end{lemma}

\begin{proof}
Let $g$ be as in Lemma~\ref{l4:norm}\textup{(\ref{l4:norm:c})} and $\beta=2+\delta$ its largest root. All roots of $g$ lie in $(-2,\beta]$, so $\house\beta=\beta\in(2,76/33)$. By a theorem of Calegari, Morrison and Snyder \cite[Thm.~1.0.5]{CMS2011}, a real cyclotomic integer with house in $(2,76/33)$ has house $(\sqrt7+\sqrt3)/2$, $\sqrt5$, $1+2\cos(2\pi/7)$, $(1+\sqrt5)/\sqrt2$ or $(1+\sqrt{13})/2$. So $\beta$ is one of these. Three of them have a conjugate $<-2$: $(\sqrt7+\sqrt3)/2$ and $(1+\sqrt5)/\sqrt2$ have the even minimal polynomials $x^4-5x^2+1$ and $x^4-6x^2+4$, and $\sqrt5$ has the conjugate $-\sqrt5$. The conjugates of $1+2\cos(2\pi/7)$ lie in $1+[-2,2]$, so its minimal polynomial is cosine. Hence $\beta=(1+\sqrt{13})/2$ and $g=x^2-x-3$. For $x^2-x-3$, $x_+=(1+\sqrt{13})/2$, $x_-=(1-\sqrt{13})/2$ and $k=0$, so both distances equal $(\sqrt{13}-3)/2$. Finally, $(\sqrt{13}-3)/2<10/33$ is equivalent to $33\sqrt{13}<119$, and $33^2\cdot13=14157<14161=119^2$.
\end{proof}

\begin{corollary}\label{c4:119}
Let $f$ be a non-cosine abelian small-span polynomial that is not equivalent to $x^2-x-3$. Then $\delta(f)>10/33$ and $\spn(f)>119/33>\sqrt{13}=\spn(x^2-x-3)$.
\end{corollary}

\begin{proof}
By Lemma~\ref{l4:cms}, $\delta(f)\ge10/33$. Equality would make $2+\delta(f)=76/33$ a root of an irreducible $g\in\Z[x]$ of degree $\ge2$, which is impossible. Then Lemma~\ref{l4:norm}\textup{(\ref{l4:norm:b})} gives $\spn(f)>3+20/33=119/33$, and $119/33>\sqrt{13}$ was checked in the proof of Lemma~\ref{l4:cms}.
\end{proof}

\begin{theorem}\label{t4:cyc}
There are only finitely many equivalence classes of non-cosine small-span polynomials whose roots are cyclotomic integers.
\end{theorem}

\begin{proof}
Let $f$ be such a polynomial and $\delta=\delta(f)$. If $\delta<10/33$, then $f$ is equivalent to $x^2-x-3$ (Lemma~\ref{l4:cms}). Otherwise, let $g$ be as in Lemma~\ref{l4:norm}\textup{(\ref{l4:norm:c})}. The roots of $g$ form an orbit of cyclotomic integers contained in $\E\delta$, with $\delta\in A:=[10/33,1/2]$. The set $A$ is compact and disjoint from $\Z$, so by Theorem~\ref{t4:unif} (in the case $d=1$) only finitely many orbits of cyclotomic integers lie in some $\E a$ with $a\in A$. Hence only finitely many polynomials $g$ occur, and every class with $\delta\ge10/33$ contains one of them.
\end{proof}

Theorem~\ref{t4:cyc} answers Question~\ref{q4:S} for abelian small-span polynomials. In the form of \cite[Problem~16.5]{McKeeSmyth2021} it reads as follows.

\begin{corollary}\label{c4:ms}
Only finitely many totally real cyclotomic integers $\alpha$ of span $<4$ with all conjugates in $[-2,5/2)$ are not conjugate to $2\cos(2\pi/n)$ for some $n\ge1$.
\end{corollary}

\begin{proof}
A rational integer in $[-2,5/2)$ is $2\cos(2\pi/n)$ for some $n\in\{1,2,3,4,6\}$, so we may assume $\deg\alpha\ge2$. The minimal polynomial $f$ of $\alpha$ is small-span. If $f$ is non-cosine, Theorem~\ref{t4:cyc} leaves finitely many classes, and each class has only finitely many root sets $\pm S+b$, $b\in\Z$, in $[-2,5/2)$. If $f$ is cosine, the orbit of $\alpha$ is $\Theta_q+b$ with $b\in\Z$ (Theorem~\ref{t2:kron}). If $b=0$, $\alpha$ is conjugate to $2\cos(2\pi/q)$. If $b\ge1$ then $\max\Theta_q<3/2$, and if $b\le-1$ then $\min\Theta_q\ge-1$. By Lemma~\ref{l2:theta} either condition bounds $q$, and then $b$ is bounded too.
\end{proof}

As noted in \S\ref{s1:intro}, among the $158$ known non-cosine classes only that of $x^2-x-3$ is abelian. Its roots form an orbit of conductor $13$.

\begin{conjecture}\label{conj4:x2x3}
Up to equivalence, $x^2-x-3$ is the only non-cosine small-span polynomial whose roots are cyclotomic integers.
\end{conjecture}

By Corollary~\ref{c4:119}, a counterexample $f$ has $\delta(f)>10/33$ and $\spn(f)>119/33$.

As written, the proofs of the uniformity in Theorem~\ref{t4:unif} via Theorem~\ref{t3:limit} and via Proposition~\ref{p4:mom}, and hence the proof of Theorem~\ref{t4:cyc}, are not effective, while Lemma~\ref{l4:cms} settles the range $\delta<10/33$ effectively.

The route of Remark~\ref{r4:cms} is effective in principle. For a Lipschitz function $\phi$ with compact support, \cite[Thm.~2.1]{Pritsker2011}, together with the discriminant bound in the proof of \cite[Thm.~2.6]{Pritsker2011}, bounds $|\int\phi\,d\rho_\alpha-\int\phi\,d\lambda_a|$, for every algebraic integer $\alpha$ of degree $n$ with all conjugates in $\E a$, by an explicit quantity that depends only on $\phi$ and $n$ (the Green's function of $\C\setminus\E a$ is a translate of that of $\C\setminus[-2,2]$) and tends to $0$ as $n\to\infty$. With $\phi(x)=x^2$, resp.\ $\phi(x)=(2+x-x^2)^2$ for $a$ near $1/2$, on a fixed neighborhood of the sets $\E a$, and with the explicit list in \cite[Cor.~9.0.3]{CMS2011}, the argument of Remark~\ref{r4:cms} and of its extension in \S\ref{s4:unif} bounds explicitly the degrees of the orbits of cyclotomic integers in $\E a$, uniformly for $a\in[10/33,1/2]$. So Conjecture~\ref{conj4:x2x3} reduces in principle to a finite computation, but we have not estimated the resulting bound.

\subsection{Dynamics}\label{s4:dyn}
We apply Theorem~\ref{t3:main} to filled Julia sets and to the parameter sets $M_d$ of the family $z^d+c$.

\begin{corollary}\label{c4:preper}
Let $f\in\Z[x]$ be monic of degree $d\ge2$. Then infinitely many preperiodic points of $f$ lie in $\Q^{\mathrm{ab}}$ if and only if there are $b\in\Z$ and $\omega\in\{1,i\}$ such that, with $L(x)=\omega^{-1}(x-b)$, the polynomial $L\circ f\circ L^{-1}$ is $x^d$, $D_d(x)$ or $D_d(-x)$.
\end{corollary}

\begin{proof}
\emph{The backward direction.} Let $\zeta$ be a root of unity of order $m$. The finite set of $m$-th roots of unity is mapped into itself by $x^d$, and the finite set $\{\xi+\xi^{-1}:\xi^{2m}=1\}$ is mapped into itself by $D_d(\pm x)$, as $D_d(\pm(\xi+\xi^{-1}))=(\pm\xi)^d+(\pm\xi)^{-d}$. So $\zeta$, resp.\ $\zeta+\zeta^{-1}$, is a preperiodic point of $L\circ f\circ L^{-1}$, and there are infinitely many such points. As $L^{-1}(x)=b+\omega x$ has coefficients in $\Q(i)\subset\Q^{\mathrm{ab}}$ and maps preperiodic points of $L\circ f\circ L^{-1}$ to preperiodic points of $f$, infinitely many preperiodic points of $f$ lie in $\Q^{\mathrm{ab}}$.

\emph{The forward direction.} Let $F_\infty=\{z:f^{\circ n}(z)\to\infty\}$, and let $K_f=\C\setminus F_\infty$ be the filled Julia set. Then $\operatorname{cap}(K_f)=1$ \cite[Thm.~6.5.1, p.~191]{Ransford1995} (with Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:mono})}). A preperiodic point of $f$ is a root of the monic polynomial $f^{\circ(k+l)}-f^{\circ k}\in\Z[x]$ for some $k\ge0$, $l\ge1$. So it is an algebraic integer whose conjugates are preperiodic, hence in $K_f$. Each orbit is finite, so $K_f$ contains infinitely many orbits of cyclotomic integers. By Theorem~\ref{t3:main}, $K=\operatorname{supp}\mu_{K_f}$ is $b+\T$ or $b+\omega[-2,2]$ with $b\in\Z$, $\omega\in\{1,i\}$. By Lemma~\ref{l2:polar} and Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:green})}, the Green's functions of $F_\infty$ and $\Omega_K\supset F_\infty$ agree on $F_\infty$ \textup{(}$F_\infty$ is connected \cite[p.~190]{Ransford1995}, so $F_\infty=\Omega_{K_f}$\textup{)}. The latter is $\log|\phi|$, with $\phi(z)=z-b$, resp.\ $\phi=J^{-1}(\omega^{-1}(z-b))$ where $J(w)=w+w^{-1}$ maps $\{|w|>1\}$ conformally onto $\C\setminus[-2,2]$: indeed $\log|\phi|$ is harmonic on $\Omega_K$, equals $\log|z|+O(1)$ at $\infty$ and tends to $0$ at $K$ \cite[Def.~4.4.1, Thm.~4.4.2, p.~106]{Ransford1995}. As $g_{F_\infty}(f(z))=d\,g_{F_\infty}(z)$ \cite[Thm.~6.5.3, p.~192]{Ransford1995}, $|\phi(f(z))|=|\phi(z)|^d$ on $F_\infty$. Since $f(F_\infty)\subset F_\infty$ and $|\phi|>1$ on $\Omega_K$, the function $\phi\circ f/\phi^d$ is holomorphic on the connected open set $F_\infty$ with modulus $1$, so it is a constant $\eta$ by the open mapping theorem. For the circle, $f(z)=b+\eta(z-b)^d$, and $\eta=1$ as $f$ is monic, so $L\circ f\circ L^{-1}=x^d$ with $\omega=1$. For a segment, $\tilde f=L\circ f\circ L^{-1}$, that is $\tilde f(x)=\omega^{-1}(f(b+\omega x)-b)$, satisfies $\tilde f(J(w))=J(\eta w^d)$, for large $|w|$ and hence for all $w\in\C^\times$. Replacing $w$ by $w^{-1}$ gives $\eta=\pm1$, so $\tilde f=\eta D_d$ (\S\ref{s2:orbits}). The leading coefficient of $\tilde f$ is $\omega^{d-1}$. If $\omega=1$, this gives $\tilde f=D_d$. If $\omega=i$, then $i^{d-1}=\pm1$, so $d$ is odd and $\tilde f=\pm D_d=D_d(\pm x)$.
\end{proof}

Corollary~\ref{c4:preper} is the case $k=\Q$, $f\in\Z[x]$ monic, of the theorem of Dvornicich and Zannier \cite[Thm.~2, p.~532]{DZ2007} (their $\Q^c$ is $\Q^{\mathrm{ab}}$), which treats all $f\in k[x]$ of degree $\ge2$ over every number field $k$, with conjugation over $\overline\Q$. Their proof also starts from Loxton's theorem, in the form of \cite[Theorem~L, p.~536]{DZ2007}, and Ji, Xie and Zhang \cite[Thm.~1.5]{JXZ2025} extend the theorem to regular endomorphisms of $\mathbb{A}^N$. Over the cyclotomic closure of a number field $k\not\subset\Q^{\mathrm{ab}}$, \cite[Theorem~L]{DZ2007} takes the place of Theorem~\ref{t2:loxton}, with coefficients in a finite subset of $k$ that need not consist of algebraic integers. As Step~2 of the proof of Theorem~\ref{t3:limit} uses that the vertex coefficients $p_c$ are algebraic integers, that proof does not extend as written.

For $d\ge2$ and $c\in\C$ let $f_c(z)=z^d+c$, and let $M_d=\{c\in\C:\text{the orbit of }0\text{ under }f_c\text{ is bounded}\}$. We call $f_c$ \emph{postcritically finite} if the orbit of its critical point $0$ is finite.

\begin{corollary}\label{c4:pcf}
For each $d\ge2$, only finitely many $c\in\Q^{\mathrm{ab}}$ make $z^d+c$ postcritically finite.
\end{corollary}

\begin{proof}
By \cite[Prop.~3.3]{BakerDeMarco2011} (with $a=0$), $M_d$ is compact, $\operatorname{cap}(M_d)=1$, and $\operatorname{supp}\mu_{M_d}=\partial M_d$. If $z^d+c$ is postcritically finite, $c$ is a root of $f_c^{\circ(k+l)}(0)-f_c^{\circ k}(0)$ for some $k\ge0$, $l\ge1$, a monic polynomial in $\Z[c]$ ($f_c^{\circ n}(0)$ is monic of degree $d^{n-1}$ in $c$ for $n\ge1$). So $c$ is an algebraic integer whose conjugates are again such parameters and lie in $M_d$. Now $\partial M_d$ is none of the three sets of Theorem~\ref{t3:main}. Indeed $M_d\supset\{|c|\le1/4\}$ (if $|c|\le1/4$ and $|z|\le1/2$ then $|z^d+c|\le1/2$), and $1\notin M_d$ (the orbit $x_0=0$, $x_{n+1}=x_n^d+1$ satisfies $x_n\ge n$). If $\partial M_d$ were a segment $S$, then $\operatorname{int}M_d$ would be a nonempty bounded open subset of the connected set $\C\setminus S$, closed in it, which is absurd. If $\partial M_d=b+\T$ with $b\in\Z$, then $\partial M_d$ would meet the segment from $0\in\operatorname{int}M_d$ to $1\notin M_d$ at a point of $(0,1)$, whereas $(b+\T)\cap\R\subset\Z$. So by Theorem~\ref{t3:main}, $M_d$ contains only finitely many orbits of cyclotomic integers, and the corollary follows.
\end{proof}

Corollary~\ref{c4:pcf} is the family $z^d+c$, over the base field $\Q$, of the theorems of Ingram and Mello \cite[Thm.~1, p.~1]{IngramMello2026} and Zhang \cite[Thm.~1.2, p.~2]{Zhang2026} (compare Noytaptim and Petsche \cite[Thm.~1, p.~365]{NoytaptimPetsche2022} for totally real $c$).

\section{Beyond cyclotomic integers}\label{s5:beyond}
We now drop the restriction to cyclotomic integers and ask which sets of capacity one contain infinitely many orbits.

\subsection{Sets with infinitely many orbits}\label{s5:N}

Robinson proved that if $E\subset\R$ is a finite union of compact intervals and $\operatorname{cap}(E)>1$, then $E$ contains infinitely many orbits \cite[p.~415; proof in \S6]{RobinsonMathZ1964}. A diagonal argument based on this theorem gives us the following: 

\begin{theorem}\label{t5:N}
There are continuum many compact sets $E\subset\R$ with $\operatorname{cap}(E)=1$ and $E=\operatorname{supp}\mu_E$ that contain infinitely many orbits.
\end{theorem}

Before proving Theorem~\ref{t5:N}, we need a few facts about capacity.
\begin{lemma}\label{l5:capfacts}
The following hold.
\begin{enumerate}
\item\label{l5:capfacts:a} If $K\subset\C$ is compact and $S\subset\C$ is finite, then $\operatorname{cap}(K\cup S)=\operatorname{cap}(K)$.
\item\label{l5:capfacts:b} Let $J\subset\R$ be compact. Then $b\mapsto\operatorname{cap}([-2,b]\cup J)$ is nondecreasing and continuous on $[-2,\infty)$.
\item\label{l5:capfacts:c} Let $E\subset\R$ be compact with $\operatorname{cap}(E)>0$. Then every nondegenerate interval contained in $E$ is contained in $\operatorname{supp}\mu_E$. In particular, if $K\subset E$ is compact, $\operatorname{cap}(K)>0$ and $E\setminus K$ contains a nondegenerate interval, then $\operatorname{cap}(K)<\operatorname{cap}(E)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(\ref{l5:capfacts:a}) We may assume $\operatorname{cap}(K\cup S)>0$. The equilibrium measure $\nu$ of $K\cup S$ has no atoms (Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:atoms})}), so it is a probability measure on $K$, and $\operatorname{cap}(K)\ge e^{I(\nu)}=\operatorname{cap}(K\cup S)\ge\operatorname{cap}(K)$.

(\ref{l5:capfacts:b}) Set $K_b=[-2,b]\cup J$. Monotonicity is clear, and right continuity follows from $K_{b_0}=\bigcap_{b>b_0}K_b$ and \cite[Thm.~5.1.3(a)]{Ransford1995}. For left continuity at $b_0>-2$, we may assume $\operatorname{cap}(K_{b_0})>0$. Let $\nu$ be its equilibrium measure. It has no atoms, and $K_{b_0}\setminus\bigcup_{b<b_0}K_b\subset\{b_0\}$, so $m_b=\nu(K_b)\to1$ as $b\uparrow b_0$. The probability measure $m_b^{-1}\nu|_{K_b}$ on $K_b$ has energy $m_b^{-2}\iint_{K_b\times K_b}\log|x-y|\,d\nu\,d\nu\to I(\nu)$ by dominated convergence, so $\liminf_{b\uparrow b_0}\operatorname{cap}(K_b)\ge\operatorname{cap}(K_{b_0})$.

(\ref{l5:capfacts:c}) Let $\mu=\mu_E$ and suppose an open interval $I'\subset E$ misses $\operatorname{supp}\mu$. By Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:frostman})}, $p_\mu\ge I(\mu)$ on $\C$, with equality on $E$ outside a polar set. The interval $I'$ is not polar, as it contains a nondegenerate compact interval, of positive capacity (Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:interval})}). Hence $p_\mu=I(\mu)$ at some point of $I'$. So $p_\mu$, harmonic on the connected set $\C\setminus\operatorname{supp}\mu$, attains its minimum there at an interior point and is constant, contradicting $p_\mu(z)=\log|z|+o(1)$ at $\infty$. For the second statement: if $\operatorname{cap}(K)=\operatorname{cap}(E)$, then $\mu_E=\mu_K$ by Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:unique})}, so $\operatorname{supp}\mu_E\subset K$, which misses the interval in $E\setminus K$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{t5:N}}]
Let $C=[-2,3/2]$, so $\operatorname{cap}(C)=7/8$, and let $O_1=\{(3\pm\sqrt5)/2\}$. One point of $O_1$ lies in $C$, and the other is $\tau=(3+\sqrt5)/2$. By Lemma~\ref{l5:capfacts}\textup{(\ref{l5:capfacts:a})} and \cite[Thm.~5.1.3(a)]{Ransford1995}, there is $\varepsilon_0\in(0,1/2]$ with $\operatorname{cap}(C\cup[\tau-\varepsilon,\tau+\varepsilon])<29/32$ for $0<\varepsilon<\varepsilon_0$. Fix such an $\varepsilon$. We construct $b_1\ge b_2\ge\dots\ge3/2$, compact sets $J_k\subset\R$, each a finite union of nondegenerate intervals, and distinct orbits $O_k$ such that, with $E_k=[-2,b_k]\cup J_1\cup\dots\cup J_k$ and $P_k=C\cup J_1\cup\dots\cup J_k$,
\[
1<\operatorname{cap}(E_k)<1+\tfrac1k,\qquad \operatorname{cap}(P_k)<\tfrac{29}{32}+\sum_{j=2}^k2^{-j-5},\qquad O_k\subset P_k,\qquad E_{k+1}\subset E_k .
\]
Start with $b_1=2$ and $J_1=[\tau-\varepsilon,\tau+\varepsilon]$, which is disjoint from $[-2,2]$. Then $\operatorname{cap}(E_1)>1$ by Lemma~\ref{l5:capfacts}\textup{(\ref{l5:capfacts:c})} and $\operatorname{cap}(E_1)\le\operatorname{cap}([-2,4])<2$. Given the data up to $k$: $E_k$ contains infinitely many orbits \cite[p.~415]{RobinsonMathZ1964}, and only finitely many contain an endpoint of a component of $E_k$. Hence we can choose an orbit $O_{k+1}$ in the interior of $E_k$, distinct from $O_1,\dots,O_k$. By Lemma~\ref{l5:capfacts}\textup{(\ref{l5:capfacts:a})} and \cite[Thm.~5.1.3(a)]{Ransford1995}, a small closed neighborhood $J_{k+1}\subset E_k$ of $O_{k+1}$ in $\R$, a finite union of closed intervals centered at the points of $O_{k+1}$, satisfies $\operatorname{cap}(P_k\cup J_{k+1})<\operatorname{cap}(P_k)+2^{-k-6}$. Let $\psi(b)=\operatorname{cap}([-2,b]\cup J_1\cup\dots\cup J_{k+1})$. Then $\psi(3/2)=\operatorname{cap}(P_{k+1})<29/32+1/64<1$ and $\psi(b_k)=\operatorname{cap}(E_k)$, as $J_{k+1}\subset E_k$. By Lemma~\ref{l5:capfacts}\textup{(\ref{l5:capfacts:b})} there is $b_{k+1}\in[3/2,b_k]$ with $1<\psi(b_{k+1})<\min(\operatorname{cap}(E_k),1+1/(k+1))$, and then $E_{k+1}\subset E_k$.

Let $E=\bigcap_kE_k$ and $b_\infty=\lim b_k$. By \cite[Thm.~5.1.3(a)]{Ransford1995}, $\operatorname{cap}(E)=\lim\operatorname{cap}(E_k)=1$. Moreover $E=[-2,b_\infty]\cup\bigcup_jJ_j$: each $J_j$ lies in $E_{j-1}$ and hence in every $E_k$, and a point $x>b_\infty$ of $E$ satisfies $x>b_k$ for large $k$, so $x\in J_1\cup\dots\cup J_k$. So every point of $E$ lies in a nondegenerate interval contained in $E$, and $E=\operatorname{supp}\mu_E$ by Lemma~\ref{l5:capfacts}\textup{(\ref{l5:capfacts:c})}. Each $O_j$ lies in $P_j\subset E$. Finally, $J_1$ is a connected component of $E_1=[-2,2]\cup J_1$, and $J_1\subset E\subset E_1$, so $J_1$ is the component of $E$ containing $\tau$. Its length $2\varepsilon$ is determined by $E$, and distinct $\varepsilon\in(0,\varepsilon_0)$ give distinct sets $E$.
\end{proof}

Since $E=\operatorname{supp}\mu_E$, the sets of Theorem~\ref{t5:N} do not arise from sets of a special form by adding a polar set, such as finitely many points. Only countably many sets have the form $H^{-1}([-2,2])$ or $H^{-1}(K_f)$ with $H,f\in\Z[x]$. More generally, any description that determines $\operatorname{supp}\mu_E$ by finitely many integral data covers only countably many sets. So Theorem~\ref{t5:N} shows that no such description of the compact sets of capacity one containing infinitely many orbits can hold without a tameness hypothesis on $E$, and the conjectures below assume one.

\subsection{Conjectures}\label{s5:conj}

Our work above and previous work by others invite many questions. We collect some of them here. 

\begin{conjecture}\label{conj5:robinson}
For every $a\in\R\setminus\Z$, $\E a$ contains only finitely many orbits.
\end{conjecture}

By Theorem~\ref{t4:A}, Conjecture~\ref{conj5:robinson} is equivalent to the finiteness of the orbits in $\E a$ that are not orbits of cyclotomic integers, that is, the orbits whose minimal polynomials have non-abelian Galois group. It would answer Question~\ref{q1:robinson}, and McKee--Smyth's Problems~16.1 (negatively) and~16.2 (positively).

\begin{conjecture}\label{conj5:A}
Let $E\subset\R$ be a finite union of nondegenerate compact intervals with $\operatorname{cap}(E)=1$. Then $E$ contains infinitely many orbits if and only if $E=H^{-1}([-2,2])$ for some nonconstant monic $H\in\Z[x]$.
\end{conjecture}

The backward direction is due to Robinson \cite[\S6, p.~425]{RobinsonMathZ1964}: if $\Theta$ is an orbit in $[-2,2]$ with minimal polynomial $P$, the roots of $P(H(x))$ are algebraic integers with all conjugates in $H^{-1}(\Theta)\subset E$. Notice that the word ``nondegenerate'' cannot be dropped as for example $[-2,2]\cup\{3\}$ has capacity one and contains infinitely many orbits, but is not of the form $H^{-1}([-2,2])$, which has no isolated points.

For $E$ as in Conjecture~\ref{conj5:A}, $E=\operatorname{supp}\mu_E$ by Lemma~\ref{l5:capfacts}\textup{(\ref{l5:capfacts:c})}, so Corollary~\ref{c4:real} proves Conjecture~\ref{conj5:A} for orbits of cyclotomic integers: such an $E$ with infinitely many of them is an interval $[b-2,b+2]$ with $b\in\Z$.

A finite union $E$ of disjoint compact intervals is $T^{-1}([-1,1])$ for a real polynomial $T$ if and only if each component of $E$ has rational $\mu_E$-measure (a known characterization, see Totik \cite[Lemma~2.2, p.~141]{Totik2001}). So, for $E$ with infinitely many orbits, Conjecture~\ref{conj5:A} predicts that these masses are rational and that $T$ can be taken to be $H/2$ with $H\in\Z[x]$ monic.

By the following lemma, Conjecture~\ref{conj5:A} for $E=\E a$ is Conjecture~\ref{conj5:robinson}. So Conjecture~\ref{conj5:A} implies Conjecture~\ref{conj5:robinson}.

\begin{lemma}\label{l5:int}
If $\E a=H^{-1}([-2,2])$ for some monic $H\in\Z[x]$, then $a\in\Z$.
\end{lemma}

\begin{proof}
Let $n=\deg H$. The map $J(w)=w+w^{-1}$ is a conformal bijection from $\{|w|>1\}$ onto $\C\setminus[-2,2]$, and $\log|J^{-1}|$ is harmonic on $\C\setminus[-2,2]$, equals $\log|z|+O(1)$ at $\infty$ and tends to $0$ at $[-2,2]$, so it is the Green's function of $\C\setminus[-2,2]$ \cite[Def.~4.4.1, Thm.~4.4.2, p.~106]{Ransford1995}. As $H$ maps $\C\setminus\E a$ into $\C\setminus[-2,2]$, the functions $u=J^{-1}\circ H$ and $v=J^{-1}(x-a)$ are holomorphic on $\C\setminus\E a$, with $|u|,|v|>1$. As in the proof of \cite[Thm.~5.2.5]{Ransford1995}, the Green's function of $\C\setminus\E a$ is both $\log|v|$ and $\frac1n\log|u|$. So $u/v^n$ is holomorphic of modulus $1$, hence constant, and it tends to $1$ at $\infty$. Thus $H(x)=v^n+v^{-n}=D_n(x-a)$, whose coefficient of $x^{n-1}$ is $-na$. So $a\in\Q$. Also $H(a+2)=D_n(2)=2$, so $a+2$ is a root of the monic polynomial $H-2\in\Z[x]$, and $a\in\Z$.
\end{proof}

For sets in the complex plane, we propose the following conjecture. We identify $\C$ with $\R^2$. A set $E\subset\C$ is \emph{semialgebraic} if it is defined by a boolean combination of polynomial equations and inequalities in $\operatorname{Re}z$ and $\operatorname{Im}z$ with real coefficients \cite[\S2.1.1, p.~25]{Coste2002}. Let $\overline{\mathbb D}$ be the closed unit disc.

\begin{conjecture}\label{conj5:AC}
Let $E\subset\C$ be a compact semialgebraic set with $\operatorname{cap}(E)=1$. If $E$ contains infinitely many orbits, then there are a nonconstant monic $H\in\Z[x]$ and a finite set $F\subset\C$ such that either
\begin{enumerate}
\item\label{conj5:AC:a} $H^{-1}(\T)\subset E\subset H^{-1}(\overline{\mathbb D})\cup F$, or
\item\label{conj5:AC:b} $H^{-1}([-2,2])\subset E\subset H^{-1}([-2,2])\cup F$.
\end{enumerate}
\end{conjecture}

Conversely, every compact $E$ of the form \textup{(\ref{conj5:AC:a})} or \textup{(\ref{conj5:AC:b})} has capacity one (Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:mono}), (\ref{t2:cap:disc}), (\ref{t2:cap:interval})}, Lemma~\ref{l5:capfacts}\textup{(\ref{l5:capfacts:a})}) and contains infinitely many orbits, those of the roots of $H(x)=\zeta$, resp.\ $H(x)=\zeta+\zeta^{-1}$, with $\zeta$ a root of unity, as in Robinson's argument above. By Theorem~\ref{t2:kron}, $H$ maps every orbit in $H^{-1}(\overline{\mathbb D})$, resp.\ $H^{-1}([-2,2])$, to $0$ or to roots of unity, resp.\ to numbers $\zeta+\zeta^{-1}$. As only finitely many orbits meet $F$, Conjecture~\ref{conj5:AC} thus predicts that all but finitely many orbits in $E$ are mapped by $H$ to torsion points of $\mathbb G_m$ or to their traces.

Theorem~\ref{t3:main} proves Conjecture~\ref{conj5:AC} for orbits of cyclotomic integers. Indeed, $S=\operatorname{supp}\mu_E$ is then $b+\T=H^{-1}(\T)$ with $H=x-b$, or $b+[-2,2]$ or $b+i[-2,2]$, which are $H^{-1}([-2,2])$ with $H=x-b$, resp.\ $H=(x-b)^2+2$. By Lemma~\ref{l2:polar}, $E\setminus\widehat S$ is polar. A polar semialgebraic set is finite, since a semialgebraic subset of $\R^2$ is a finite union of sets homeomorphic to cubes $(0,1)^d$ \cite[\S2.3.4]{Coste2002} and a continuum has positive capacity \cite[Thm.~5.3.2(a)]{Ransford1995}.

Semialgebraicity is a tameness hypothesis of the kind Theorem~\ref{t5:N} necessitates. Filled Julia sets of polynomials are not semialgebraic in general, and for them we propose the following. For monic $f\in\C[x]$ of degree $\ge2$ let $K_f$ be its filled Julia set, the set of $z\in\C$ with bounded orbit under $f$. For nonconstant monic $H\in\C[x]$, $\operatorname{cap}(H^{-1}(K_f))=1$ \cite[Thms.~5.2.5 and~6.5.1]{Ransford1995} (with $\operatorname{cap}(K_f)=\operatorname{cap}(\partial_eK_f)$, Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:mono})}).

\begin{conjecture}\label{conj5:P}
Let $H,f\in\C[x]$ be monic, $H$ nonconstant and $\deg f\ge2$. The coefficients may be transcendental. Then $E=H^{-1}(K_f)$ contains infinitely many orbits if and only if $E=H_1^{-1}(K_{f_1})$ for some monic $H_1,f_1\in\Z[x]$ with $H_1$ nonconstant and $\deg f_1\ge2$.
\end{conjecture}

For $f=x^2-2$, $K_f=[-2,2]$, so Conjecture~\ref{conj5:P} applies to the sets of Conjecture~\ref{conj5:A} of the form $H^{-1}([-2,2])$, with the integral data $(H_1,f_1)$ in place of an integral $H$. The following proposition proves the backward direction of Conjecture~\ref{conj5:P} and its forward direction for orbits of cyclotomic integers.

\begin{proposition}\label{p5:P}
The following hold.
\begin{enumerate}
\item\label{p5:P:a} If $H_1,f_1\in\Z[x]$ are monic, $H_1$ nonconstant and $\deg f_1\ge2$, then $H_1^{-1}(K_{f_1})$ contains infinitely many orbits.
\item\label{p5:P:b} Let $H,f$ be as in Conjecture~\ref{conj5:P}. If $E=H^{-1}(K_f)$ contains infinitely many orbits of cyclotomic integers, then $E$ is $b+\overline{\mathbb D}=(x-b)^{-1}(K_{x^2})$, $b+[-2,2]=(x-b)^{-1}(K_{x^2-2})$ or $b+i[-2,2]=((x-b)^2+2)^{-1}(K_{x^2-2})$ for some $b\in\Z$.
\end{enumerate}
\end{proposition}

\begin{proof}
(\ref{p5:P:a}) Let $d=\deg f_1$. A preperiodic point $z$ of $f_1$ is a root of the monic polynomial $f_1^{\circ(k+m)}-f_1^{\circ k}\in\Z[x]$ for some $k\ge0$, $m\ge1$. The roots of $H_1(x)=z$ are then roots of the monic polynomial $f_1^{\circ(k+m)}(H_1)-f_1^{\circ k}(H_1)\in\Z[x]$. So they are algebraic integers, and each of their conjugates $\alpha'$ satisfies $f_1^{\circ(k+m)}(H_1(\alpha'))=f_1^{\circ k}(H_1(\alpha'))$. Thus $H_1(\alpha')$ is preperiodic, hence in $K_{f_1}$, and $\alpha'\in H_1^{-1}(K_{f_1})$. As every orbit is finite, it suffices to show that $f_1$ has infinitely many preperiodic points. Let $w$ be a fixed point of $f_1$ with $f_1^{-1}(w)\ne\{w\}$. It exists, since if $f_1^{-1}(w)=\{w\}$ for a fixed point $w$, then $f_1=w+(x-w)^d$, and $w+1$ is a fixed point with $d$ preimages. The set $B=\{x:f_1^{\circ n}(x)=w\text{ for some }n\ge0\}$ consists of preperiodic points and satisfies $f_1^{-1}(B)=B$. If $B$ were finite, counting preimages with multiplicity would give $d|B|=\sum_{x\in B}\operatorname{mult}_x(f_1)$ with each multiplicity at most $d$. So every point of $B$ would be the only preimage of its image, contradicting $f_1^{-1}(w)\ne\{w\}$.

(\ref{p5:P:b}) As $\operatorname{cap}(E)=1$, $S=\operatorname{supp}\mu_E$ is one of the three sets of Theorem~\ref{t3:main}. Let $K=\widehat S$. So $K=b+\overline{\mathbb D}$ if $S=b+\T$, and $K=S$ otherwise. By Lemma~\ref{l2:polar}, $\mu_E=\mu_S$ and $E\setminus K$ is polar. The potential $p_{\mu_S}$ vanishes on $K$, by Lemma~\ref{l2:arcsine}\textup{(\ref{l2:arcsine:b})} for the segments (after $z\mapsto(z-b)/i$ in the third case), and because $p_{\mu_S}(z)=\log\max(1,|z-b|)$ by Jensen's formula for $b+\T$. It is harmonic and positive on $\C\setminus K=\Omega_S$ (Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:green})}).

Let $g_f$ be the Green's function of $\C\setminus K_f$ with pole at $\infty$, extended by $0$ to $K_f$. It is continuous on $\C$ \cite[Cor.~6.5.5 and its proof, Thm.~4.4.9]{Ransford1995}. So $G=\frac1{\deg H}\,g_f\circ H$ is continuous on $\C$, vanishes exactly on $E$, and is harmonic and positive on $\C\setminus E$ \cite[Thm.~4.4.3]{Ransford1995}. By the maximum principle, $\C\setminus E$ has no bounded component, since $G$ would vanish on its boundary. So $\C\setminus E=\Omega_E$, and $G$ is the Green's function of $\Omega_E$, as in the proof of \cite[Thm.~5.2.5]{Ransford1995}. By Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:green})}, $G=p_{\mu_E}=p_{\mu_S}$ on $\C\setminus E$. As $p_{\mu_S}$ vanishes on $K$ and $G$ is positive on $\C\setminus E$, we get $K\subset E$. Conversely, $E\setminus K=E\cap\Omega_S$ is polar, so it contains no disc. As $\Omega_S$ is open, no point $z_0\in E\setminus K$ is interior to $E$, so $z_0\in\partial E$. Then $p_{\mu_S}(z_0)>0$, while $p_{\mu_S}=G\to G(z_0)=0$ along points of $\C\setminus E$ tending to $z_0$. This contradicts the continuity of $p_{\mu_S}$ at $z_0\in\Omega_S$. So $E=K$.
\end{proof}

\subsection{Special structure}\label{s5:special}
For $a\in\Z$, infinitude comes from torsion: $\alpha=a+\zeta+\zeta^{-1}$. Analogous finiteness statements in which only special (torsion, group, dynamical) structure produces infinitely many points at the threshold (capacity one, or height zero) include Kronecker's theorem, Manin--Mumford \cite{Raynaud1983}, Bogomolov \cite{Ullmo1998,Zhang1998} and Zilber--Pink \cite{Zilber2002,Pink2005,Zannier2012}. Theorem~\ref{t4:A} states that for $a\notin\Z$ torsion structure yields only finitely many orbits in $\E a$ (for instance $1+\Theta_7\subset\E{1/4}$). Auxiliary-polynomial arguments balance exactly at capacity $1$: for nonzero $Q\in\Z[x]$, $\int\log|Q|\,d\mu_{\E a}\ge0$ \cite[Thms.~3.3.4, 4.4.9 and~5.2.1]{Ransford1995}, and the integer Chebyshev constant of $\E a$ is $1$ \cite[eq.~(1.7)]{Pritsker2005}. So such arguments alone cannot decide Question~\ref{q1:robinson}.

Specifically, arguments of capacity type are first order: they weigh the size of a set against the integrality of a single quantity (a discriminant, a resultant, a lattice determinant). They decide finiteness when the capacity is less than one, and they give infinitude when it exceeds one under the hypotheses of the theorems of Fekete--Szeg\H{o} \cite{FeketeSzego1955} and Robinson \cite{RobinsonMathZ1964}. Fekete's theorem, the theorems of Fekete--Szeg\H{o} and Robinson, equidistribution of small points, and Coppersmith's method for small roots \cite{Coppersmith1997}, whose success threshold is a capacity condition \cite{CHHS2016}, all have this form. At capacity exactly one, the first-order terms balance, and the answer depends on finer information. In Bogomolov's conjecture, it was supplied by a second application of equidistribution, made possible by having a group law \cite{Ullmo1998,Zhang1998}. In Lehmer's problem, Dobrowolski's bound used Frobenius congruences \cite{Dobrowolski1979}. In Theorem~\ref{t3:main} the second-order input is torsion: Loxton's theorem (Theorem~\ref{t2:loxton}) forces the orbits onto torsion points of a fixed torus, and the equidistribution of Galois orbits of torsion points (Lemma~\ref{l2:diag}) supplies the second application of equidistribution. \textit{This} is why the cyclotomic case can be settled. For $\E a$ with $a\notin\Z$ no such additional structure is \textit{currently} known. The following meta-conjecture asserts that without such structure there are only finitely many orbits:

\begin{metaconj}[Rigidity at capacity one]
Infinitely many orbits in a tame set of capacity one arise only from special structure: torsion of an algebraic group, or preperiodic points of an arithmetic dynamical system.
\end{metaconj}

This is only a heuristic principle as we do not define ``special structure'' in general, and thus in this form it cannot be falsified. Its role is to organize precise conjectures in particular settings, as the Zilber--Pink philosophy does for unlikely intersections. For $\E a$ it predicts Conjecture~\ref{conj5:robinson}: the special structure known on intervals of length four is $\mathbb{G}_m$-torsion via Chebyshev polynomials, which requires $a\in\Z$, and Theorem~\ref{t4:A} shows that torsion yields only finitely many orbits when $a\notin\Z$. Conjectures~\ref{conj5:A}, \ref{conj5:AC} and~\ref{conj5:P} are precise forms of this principle for tame sets and for Julia sets (Theorem~\ref{t5:N} shows that some tameness hypothesis is necessary). Robinson's sets $\{x\in\R:|H(x)|\le2\}$ of capacity one, which contain infinitely many orbits, namely those in the sets $H^{-1}(\Theta_q)$ \cite[\S6, p.~425]{RobinsonMathZ1964}, are instances: $H$ maps these orbits onto the sets $\Theta_q$, which consist of traces $\zeta+\zeta^{-1}$ of roots of unity and also of preperiodic points of $x^2-2$. In arithmetic dynamics, the meta-conjecture has a counterpart in the conjecture of Baker and DeMarco that the postcritically finite maps are Zariski dense in an irreducible $N$-dimensional algebraic family of critically marked rational maps if and only if at most $N$ of the critical points are dynamically independent \cite[Conj.~1.10]{BakerDeMarco2013}. Favre and Gauthier proved it for curves in the space of cubic polynomials \cite[Thm.~A]{FavreGauthier2016}. Related results: when $\operatorname{cap}(E)=1$, every suitable neighborhood of $E$ contains infinitely many orbits \cite[Thm.~1.5(A)]{Rumely2013}, and, for $E$ symmetric about $\R$ and regular for the Dirichlet problem, such orbits have minimal polynomials whose filled Julia sets converge to the polynomial hull of $E$ \cite[Thm.~2]{BayraktarEfe2026}. In arithmetic dynamics, two rational maps with infinitely many common preperiodic points, or (over a number field) with points of arbitrarily small height for both, have the same preperiodic points \cite[Thm.~1.2]{BakerDeMarco2011}, \cite[Thm.~3]{PST2012}. In general, one feels some fundamental force behind these things, and it would be of much interest to see this meta-conjecture explored further.

\section{Real sets and bounded degree over \texorpdfstring{$\Q^{\mathrm{ab}}$}{Q-ab}}\label{bd:sec}

We close by partially extending Corollary~\ref{c4:real} to orbits of bounded degree over $\Q^{\mathrm{ab}}$. The reason for ending on this is that the answer has exactly the shape predicted by Conjecture~\ref{conj5:A}. For an integer $e\ge1$ and $c\in\C^e$ let $P_c(x)=x^e+\sum_{i=1}^e(-1)^ic_ix^{e-i}$ and $R(c)=e^{-1}\sum\delta_z$, the sum over the roots $z$ of $P_c$ with multiplicity. By Rouch\'e's theorem the roots depend continuously on $c$, so $c\mapsto\int\phi\,dR(c)$ is continuous for $\phi\in C(\C)$. For a vector $G$ of $e$ Laurent polynomials in $Y=(Y_1,\dots,Y_r)$ let $\nu_G=\int_{\T^r}R(G(Y))\,dY$, that is, $\int\phi\,d\nu_G=\int_{\T^r}\int\phi\,dR(G(Y))\,dY$. A nonzero Laurent polynomial vanishes only on a null set of $\T^r$ (induction on $r$ and Fubini's theorem).

\begin{proposition}\label{bd:struct}
Let $\alpha_1,\alpha_2,\dots$ be algebraic integers of bounded house in pairwise distinct orbits with $[\Q^{\mathrm{ab}}(\alpha_n):\Q^{\mathrm{ab}}]\le d$, and suppose that $\rho_{\alpha_n}\to\rho$ weakly, where $S=\operatorname{supp}\rho$ is contained in a compact set of capacity $\le1$. Then $\rho=\mu_S$, and there are $e\le d$, $r,M\ge1$ and $G\in\Z[\zeta_M][Y_1^{\pm1},\dots,Y_r^{\pm1}]^e$ such that
\textup{(a)} $\nu_{\sigma G}=\rho$ for every $\sigma\in\Gal(\Q(\zeta_M)/\Q)$, acting on coefficients, and
\textup{(b)} $e\int z^j\,d\rho\in\Z$ for every $j\ge0$.
\end{proposition}

\begin{proof}
As in the proof of Theorem~\ref{t3:limit}, $\operatorname{cap}(S)=1$ and $\rho=\mu_S$ (Theorem~\ref{t2:serre}). So $\rho$ has no atoms, and a probability measure $\nu$ on $S$ has $I(\nu)\le0$, with equality only if $\nu=\rho$. We pass to subsequences freely, and let $e=[\Q^{\mathrm{ab}}(\alpha_n):\Q^{\mathrm{ab}}]$ for all $n$.

\emph{Torus.} As in the proof of Proposition~\ref{p4:mom} (with $r$ there replaced by $e$), we may fix $N$, disjoint $J_1,\dots,J_e\subseteq\{1,\dots,N\}$ and torsion points $x_n\in\T^N$ of order $m_n$ such that the minimal polynomial of $\alpha_n$ over $\Q^{\mathrm{ab}}$ is $P_{\Sigma(x_n)}$, where $\Sigma=(\Sigma_1,\dots,\Sigma_e)$, $\Sigma_i(x)=\sum_{j\in J_i}\eu(x_j)$. With $F_n=\Q(\zeta_{m_n})$, each $\sigma_t\in\Gal(F_n/\Q)$ has $e$ extensions to $F_n(\alpha_n)$, mapping $\alpha_n$ to the $e$ roots of $\sigma_tP_{\Sigma(x_n)}=P_{\Sigma(tx_n)}$, and each embedding of $\Q(\alpha_n)$ has equally many extensions to $F_n(\alpha_n)$. Hence $\rho_{\alpha_n}=\int R(\Sigma(x))\,d\nu_{x_n}(x)$. Step~1 of the proof of Theorem~\ref{t3:limit}, from the application of Lemma~\ref{l2:diag} through \eqref{e3:gal}, concerns only the points $x_n$ and the coordinates of the chosen torsion points $c$, so it applies verbatim with the vector $\Sigma$ in place of the scalar sum: $\nu_{x_n}\to|\cC|^{-1}\sum_{c\in\cC}\Haar(c+V^0)$, with $G_c(Y)=\Sigma(c+\Lambda y)\in\Z[\zeta_M][Y^{\pm1}]^e$ and permutations $\pi_s$ of $\cC$ satisfying \eqref{e3:gal}. As $x\mapsto\int\phi\,dR(\Sigma(x))$ is continuous,
\begin{equation}\label{bd:avg}
\rho=|\cC|^{-1}\textstyle\sum_{c\in\cC}\nu_{G_c}.
\end{equation}

\emph{Energy.} Let $\varrho(a,b)\in\Z[a_1,\dots,a_e,b_1,\dots,b_e]$ be the resultant of $P_a$ and $P_b$, the product of $z-w$ over the roots $z$ of $P_a$ and $w$ of $P_b$, and set $F_c(Y,Y')=\varrho(G_c(Y),G_c(Y'))\in\Z[\zeta_M][Y^{\pm1},Y'^{\pm1}]$. Then $F_c\ne0$: otherwise, fixing $Y'$, for some root $w$ of $P_{G_c(Y')}$ the Laurent polynomial $Y\mapsto P_{G_c(Y)}(w)$ vanishes on a set of positive measure, hence identically, and $\rho\ge(e|\cC|)^{-1}\delta_w$ by \eqref{bd:avg}, an atom. By \eqref{bd:avg}, $\nu_{G_c}\le|\cC|\rho$ is a probability measure on $S$, so $I(\nu_{G_c})\le0$. As in Step~2(b) of the proof of Theorem~\ref{t3:limit}, $I(\nu_{G_c})=e^{-2}\iint\log|F_c(Y,Y')|\,dY\,dY'=e^{-2}\mm(F_c)$. As $\varrho$ has integer coefficients, \eqref{e3:gal} gives $F_{\pi_s(c)}(Y,Y')=(\sigma_sF_c)(\eu(y_0)Y,\eu(y_0)Y')$, and translation invariance, Galois averaging and Lemma~\ref{l2:vertex} give $\sum_cI(\nu_{G_c})\ge0$ exactly as in Step~2(b). So $\nu_{G_c}=\rho$ for every $c$, and by \eqref{e3:gal}, $\nu_{\sigma_sG_c}=\nu_{G_{\pi_s(c)}}=\rho$. Fix $c$ and set $G=G_c$. This is (a), and $r\ge1$ as $\rho$ has no atoms.

\emph{Moments.} Let $p_j\in\Z[c_1,\dots,c_e]$ give the $j$-th power sum of the roots of $P_c$. By (a), $e\int z^j\,d\rho$ is the constant coefficient of $p_j(G)$, an element of $\Z[\zeta_M]$, and its image under $\sigma$ is the constant coefficient of $p_j(\sigma G)$, which is $e\int z^j\,d\nu_{\sigma G}=e\int z^j\,d\rho$.
\end{proof}

Proposition~\ref{bd:struct}(b) improves the denominator $r\varphi(L)$ in the proof of Proposition~\ref{p4:mom} to $e$.

\begin{theorem}\label{bd:real}
Let $E\subset\R$ be compact with $\operatorname{cap}(E)=1$, and suppose that $E$ contains infinitely many orbits of algebraic integers $\alpha$ with $[\Q^{\mathrm{ab}}(\alpha):\Q^{\mathrm{ab}}]\le d$. Then there are $e\le d$ and a monic $H\in\Q[x]$ of degree $e$ such that:
\begin{enumerate}
\item\label{bd:real:a} $\operatorname{supp}\mu_E=H^{-1}([-2,2])$, a finite union of disjoint nondegenerate compact intervals, and $E\setminus\operatorname{supp}\mu_E$ is polar.
\item\label{bd:real:b} $e\int x^j\,d\mu_E\in\Z$ for all $j\ge0$, and it is the $j$-th power sum of the roots of $H$ for $1\le j<2e$. So $k!$ times the coefficient of $x^{e-k}$ in $H$ is an integer, and $H\in\Z_\ell[x]$ for every prime $\ell>e$.
\item\label{bd:real:c} The simple roots of $H^2-4$, which are the endpoints of the components of $\operatorname{supp}\mu_E$, are algebraic integers, and the other roots are double.
\item\label{bd:real:d} If $H-2$ or $H+2$ has at most one multiple root, or $\operatorname{supp}\mu_E$ is an interval, then $H\in\Z[x]$. This holds if $e\le5$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\mu=\mu_E$ and $K=\operatorname{supp}\mu$. Pairwise non-conjugate $\alpha_n$ as in the hypothesis have $\rho_{\alpha_n}\to\mu$ (Corollary~\ref{t2:equi}) and house $\le\max_E|x|$, so Proposition~\ref{bd:struct} applies with $S=K$.

\emph{Shape of $K$.} The set of roots of the $P_{G(Y)}$, $Y\in\T^r$, is compact, and it is $K$: near a root of $P_{G(Y_0)}$ lies a root of $P_{G(Y)}$ for every $Y$ in a neighborhood of $Y_0$, so the roots lie in $\operatorname{supp}\nu_G=K$, and $\nu_G$ vanishes off this closed set. So all these roots are real, and $K$ is the projection to the last coordinate of the real algebraic set of $(a,b,x)\in\R^{2r+1}$ with $a_k^2+b_k^2=1$ and $\operatorname{Re}P_{G(Y)}(x)=\operatorname{Im}P_{G(Y)}(x)=0$, where $Y_k^{\pm1}=a_k\pm ib_k$. By the Tarski--Seidenberg theorem \cite[Thm.~2.3, p.~26]{Coste2002} $K$ is semialgebraic, hence a finite union of points and open intervals \cite[p.~26]{Coste2002}. Being closed without isolated points, it is a disjoint union of nondegenerate compact intervals $K_1,\dots,K_l$. As all roots lie in $K$, by continuity of roots the number $k_j$ of roots of $P_{G(Y)}$ in $K_j$ is locally constant, hence constant on $\T^r$. So $\mu(K_j)=k_j/e$.

\emph{Construction of $H$} \textup{(}cf.\ \cite[Lemma~2.2, pp.~141--142]{Totik2001}\textup{)}. Let $\Omega_K=\C\setminus K$, which is connected as $K\subset\R$, and $C(z)=\int(z-x)^{-1}d\mu(x)$, holomorphic on $\Omega_K$. For a closed curve $\gamma$ in $\Omega_K$, $\frac1{2\pi i}\oint_\gamma C=\int n(\gamma,x)\,d\mu(x)=\sum_jn(\gamma,K_j)k_j/e$ by Fubini's theorem. So $F(z)=\exp(e\int_{z_0}^zC)$ is well defined and holomorphic on $\Omega_K$, with $F'/F=eC$. As $\partial p_\mu/\partial z=C/2$, $\log|F|-ep_\mu$ is constant, and since $C(z)=z^{-1}+O(z^{-2})$ and $p_\mu(z)=\log|z|+o(1)$ at $\infty$, we may normalize so that $|F|=e^{ep_\mu}$ and $F(z)=z^e(1+O(z^{-1}))$. Then $\overline{F(\bar z)}=F(z)$, as $\mu$ lives on $\R$ and both sides have the same logarithmic derivative and normalization. As $\operatorname{cap}(K)=1$ (Lemma~\ref{l2:polar}), $p_\mu=g_{\Omega_K}(\cdot,\infty)>0$ on $\Omega_K$ (Theorem~\ref{t2:cap}\textup{(\ref{t2:cap:green})}). Every point of $K=\partial\Omega_K$ lies in a nondegenerate component of $\partial\Omega_K$, so it is regular \cite[Thm.~4.2.2, p.~92]{Ransford1995}, so $p_\mu(z)\to0$ as $z\to K$ \cite[Thm.~4.4.9, p.~111]{Ransford1995}. Thus $|F|>1$ on $\Omega_K$, and $|F(z)|\to1$ as $z\to K$.

Let $H=F+1/F$ on $\Omega_K$. Let $x_0$ be interior to some $K_j$, $B$ an open disc centered at $x_0$ with $B\cap\R\subset K_j$, and $B^\pm=B\cap\{\pm\operatorname{Im}z>0\}$. By the Schwarz reflection principle, $\log|F|$ extends from $B^+$ to a harmonic $v=\operatorname{Re}h$ on $B$, $h$ holomorphic, with $v(\bar z)=-v(z)$. Then $Fe^{-h}$ is a constant $\eu(\theta)$ on $B^+$, and $\tilde F=\eu(\theta)e^h$ extends $F|_{B^+}$ to $B$. The holomorphic function $\tilde F(z)\overline{\tilde F(\bar z)}$ has modulus $e^{v(z)+v(\bar z)}=1$, so it is the constant $|\tilde F(x_0)|^2=1$. On $B^-$, $\overline{\tilde F(\bar z)}=\overline{F(\bar z)}=F(z)$, so $\tilde F=1/F$. Hence $H=\tilde F+1/\tilde F$ on $B\setminus\R$, and $H$ extends holomorphically to $B$, with $H=2\operatorname{Re}\tilde F\in[-2,2]$ on $B\cap\R$. Near the finitely many endpoints of the $K_j$, $H$ is bounded, so they are removable singularities. Thus $H$ is entire, and as $H(z)=z^e(1+O(z^{-1}))$, a monic real polynomial of degree $e$. As $H(K)\subset[-2,2]$, $|F|>1$ on $\Omega_K$, and $w+w^{-1}\in[-2,2]$ implies $|w|=1$, we get $K=H^{-1}([-2,2])$. By Lemma~\ref{l2:polar}, $E\setminus\widehat K=E\setminus K$ is polar, as $\C\setminus K$ is connected.

\emph{Moments.} From $H'=F'(1-F^{-2})$ and $(F-F^{-1})^2=H^2-4$, at $\infty$,
\begin{equation}\label{bd:stieltjes}
eC=\frac{F'}F=\frac{H'}{F-F^{-1}}=\frac{H'}H\Bigl(1-\frac4{H^2}\Bigr)^{-1/2}=\frac{H'}H+O\bigl(z^{-2e-1}\bigr).
\end{equation}
Comparing $eC=\sum_{j\ge0}e(\int x^jd\mu)z^{-j-1}$ with $H'/H=\sum_{j\ge0}p_jz^{-j-1}$, $p_j$ the power sums of the roots of $H$, gives (\ref{bd:real:b}), the last assertions by Newton's identities.

\emph{Roots of $H^2-4$.} Let $f(u)=eC(1/u)=\sum_{j\ge0}e(\int x^jd\mu)u^{j+1}\in\Z[[u]]$. By \eqref{bd:stieltjes}, $f^2=H'(1/u)^2/(H(1/u)^2-4)=A/B$ with coprime $A,B\in\Q[u]$. For a prime $\ell$ and an embedding $\iota\colon\overline\Q\to\C_\ell$, the series $f^2$ converges on $\{|u|_\ell<1\}$, where $Bf^2=A$. So $B$ has no root $u_0$ with $|\iota(u_0)|_\ell<1$. Let $x_0$ be a simple root of $H^2-4$. We may assume $x_0\ne0$, as $0$ is an algebraic integer. Then $H'(x_0)\ne0$, so $B(1/x_0)=0$ and $|\iota(x_0)|_\ell\le1$ for all $\ell$ and $\iota$. Hence $x_0$ is an algebraic integer.

Let $x_0\in K$ and let $m$ be the order of $H-H(x_0)$ at $x_0$. Near $x_0$, $H-H(x_0)=\psi^m$ with $\psi$ biholomorphic, so for small $\varepsilon>0$ the points near $x_0$ with $H-H(x_0)\in[-\varepsilon,0]$, and those with $H-H(x_0)\in[0,\varepsilon]$, form $m$ arcs from $x_0$ each. The arcs that map into $[-2,2]$ lie in $K\subset\R$, and at most two arcs from $x_0$ lie in $\R$. If $|H(x_0)|<2$, this gives $m=1$, and $x_0$ is interior to $K$. If $H(x_0)=\pm2$, it gives $m\le2$. If $m=2$, the two arcs lie on both sides of $x_0$ and $x_0$ is interior, while if $m=1$, $H$ is monotone near $x_0$ and $x_0$ is an endpoint. This proves (\ref{bd:real:c}).

\emph{Integrality.} Suppose $H-2$ has at most one double root $\beta$. As $H-2\in\Q[x]$, $\beta$ is fixed by Galois, so $\beta\in\Q$, and $Q=(H-2)/(x-\beta)^2$ (or $Q=H-2$ if there is no $\beta$) is a monic polynomial in $\Q[x]$ whose roots are algebraic integers by (\ref{bd:real:c}). So $Q\in\Z[x]$. If $\beta$ exists, write $Q=x^{e-2}+q_1x^{e-3}+q_2x^{e-4}+\cdots$ (with $q_k=0$ for $k>e-2$). By (\ref{bd:real:b}), the coefficients $q_1-2\beta$ and $q_2-2\beta q_1+\beta^2$ of $x^{e-1}$ and $x^{e-2}$ in $H-2$ lie in $\Z$ and $\frac12\Z$. So $b=2\beta\in\Z$ and $b^2/4\in\frac12\Z$. Thus $b$ is even, and $H-2=(x-\beta)^2Q\in\Z[x]$. Likewise for $H+2$. If $K$ is an interval, it is $\E a$ for some $a$, as $\operatorname{cap}(K)=1$. Then $\mu=\lambda_a$ (Lemmas~\ref{l2:arcsine}\textup{(\ref{l2:arcsine:c})} and~\ref{l2:polar}), $a\in\Z$ by Proposition~\ref{p4:mom}, and $H=D_e(x-a)\in\Z[x]$, with the Dickson polynomial $D_e$ of \S\ref{s2:orbits}, by the proof of Lemma~\ref{l5:int}. In the remaining case $K$ is not an interval, so $l\ge2$, and $H-2$ and $H+2$ have at least two double roots each, so the number $\delta$ of double roots of $H^2-4$ is at least $4$. As the $2l$ endpoints of the components of $K$ are the simple roots of $H^2-4$ and the other roots are double, $2e=2l+2\delta$, so $e=l+\delta\ge6$.
\end{proof}

Conversely, if $H\in\Z[x]$ is monic of degree $e$, the roots of $H(x)=\zeta+\zeta^{-1}$, $\zeta$ a root of unity, have degree $\le e$ over $\Q^{\mathrm{ab}}$ and lie in infinitely many orbits contained in $H^{-1}([-2,2])$. As $E=\operatorname{supp}\mu_E$ for $E$ as in Conjecture~\ref{conj5:A} (Lemma~\ref{l5:capfacts}\textup{(\ref{l5:capfacts:c})}), Theorem~\ref{bd:real}(\ref{bd:real:d}) gives:

\begin{corollary}\label{bd:A2}
Let $E\subset\R$ be a finite union of nondegenerate compact intervals with $\operatorname{cap}(E)=1$. Then $E$ contains infinitely many orbits of algebraic integers of degree $\le5$ over $\Q^{\mathrm{ab}}$ if and only if $E=H^{-1}([-2,2])$ for a nonconstant monic $H\in\Z[x]$ of degree $\le5$.
\end{corollary}

\begin{conjecture}\label{bd:conj}
In Theorem~\ref{bd:real}, $H\in\Z[x]$.
\end{conjecture}

Conjecture~\ref{bd:conj} implies the forward direction of Conjecture~\ref{conj5:A} for orbits of bounded degree over $\Q^{\mathrm{ab}}$. By Theorem~\ref{bd:real}, it holds if $e\le5$, and only primes $\ell\le e$ are at issue. The smallest case not covered is $e=6$, for instance with $\operatorname{supp}\mu_E$ two intervals of $\mu_E$-mass $1/6$ and $5/6$, where $H-2$ and $H+2$ have two double roots each.

Notice that Conjecture~\ref{bd:conj} does not depend on the choice of $e$. The construction of $H$ in the proof of Theorem~\ref{bd:real} applies to every $e\ge1$ with $e\mu_E(K_j)\in\Z$ for all $j$, that is, to the multiples of the least such $e_0$, and gives $F_e$ and $H_e=F_e+1/F_e$. By the proof of Lemma~\ref{l5:int}, $H_e$ is the only monic polynomial $H$ of degree $e$ with $H^{-1}([-2,2])=\operatorname{supp}\mu_E$: for such $H$, $J^{-1}\circ H$ is holomorphic on $\Omega_K$, has modulus $e^{ep_{\mu_E}}$ and is $z^e(1+O(z^{-1}))$ at $\infty$, so it equals $F_e$. As $F_e=F_{e_0}^{e/e_0}$, we get $H_e=D_{e/e_0}\circ H_{e_0}$. Moreover $H_{e_0}\in\Q[x]$ by \eqref{bd:stieltjes} for $e_0$, as the moments of $\mu_E$ are rational. If $D_k(H_{e_0})\in\Z[x]$ for some $k\ge1$, then $H_{e_0}$ divides the monic polynomial $D_k(H_{e_0})-D_k(0)\in\Z[x]$, so its roots are algebraic integers and $H_{e_0}\in\Z[x]$. Hence $H_e\in\Z[x]$ if and only if $H_{e_0}\in\Z[x]$.

\subsection*{Use of AI tools}
Generative AI was used throughout all facets of this project. The models used were Anthropic's Claude models, particularly Claude Opus 5.5.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}